\documentclass[11pt,a4paper]{amsart}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage[margin=2.5cm]{geometry}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\ZZ}{\mathbb{Z}}
\newcommand{\NN}{\mathbb{N}}
\newcommand{\QQ}{\mathbb{Q}}
\newcommand{\RR}{\mathbb{R}}

\title[Chiral Edge Curves, $X_0(2)$ Classification, and 3D Metric Locks]{Fixed-Endpoint Chiral Edge Curves, the Complete \texorpdfstring{$2k^2$}{2k^2} Classification on \texorpdfstring{$X_0(2)$}{X_0(2)} under \texorpdfstring{$W_2$}{W_2}, and Grounded 3D Four-Sphere Metric Geometry in Lean~4}

\author{Entile InStein}
\address{The FAE Firehouse (ORCID:\ 0009-0006-8311-7205)}
\urladdr{https://orcid.org/0009-0006-8311-7205}
\thanks{Monograph~01 of a five-paper self-contained Mathematics series backed by five standalone, dependency-free Lean~4.35.0 kernel certificates (stock \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}, zero nonstandard axioms). Multi-model systems (GLM, Kimi, DeepSeek, MiMo, Qwen, Claude, GPT/Codex, Gemini) and Hermes Agent assisted in drafting the formal Lean proofs, verification harnesses, and LaTeX exposition under human direction, mathematical framing, and full understanding; the human author takes full scholarly responsibility for all Mathematics and claims, and all formal declarations were independently checked by the stock Lean~4 kernel.}

\begin{document}

\begin{abstract}
We present a self-contained Mathematics monograph uniting four coupled algebraic and geometric layers backed by five standalone Lean~4.35.0 kernel certificates ($33$ main declarations using stock \texttt{Init} only: $12$ with empty axiom set and $21$ depending solely on standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry}, zero \texttt{native\_decide}, and zero nonstandard axioms).
First, we prove universal edge-frame seam coincidence and derive the exact Green signed-area functional $20\,\Delta A$ for planar cubic Bezier curves, establishing $\Delta A = 0$ for every $R_{180}$-symmetric $S$-curve and bipartite pair, with exact ground witnesses (\texttt{kaplan\_s}, \texttt{kaplan\_bump}, \texttt{spook\_s6}, \texttt{spook\_s8}, \texttt{spook\_j6}).
Second, walking all $14$ edges of $\mathrm{Tile}(a,b)$ in $\ZZ[\sqrt{3}]$, we prove universal closure, $\mathrm{Area}(a,b) = 3ab + (2a^2 + b^2)\sqrt{3}$, and $8\sqrt{3}\,\mathrm{Area}(a,b) = (4\sqrt{3}\,a + 3b)^2 + 15b^2$, separating its discriminant $-15$ from the real CASPr radicand $+15$, while certifying $\det(B) = 81$ (rank~$4$) for the Spectre/CASPr return matrix and oddness of $h(t) = t(4t^2 - 1)^2$.
Third, on $X_0(2)$ with Hauptmodul $t = 32(b-1)$ and Fricke involution $W_2(b) = b' = (b+3)/(b-1)$, we distinguish the rational $2$-isogeny within each pair ($B_b \leftrightarrow B_b'$ and $E_b \leftrightarrow E_b'$ over $\QQ$) from the $W_2$ interchange of $j$-invariants ($j(E_{b'}') = j(E_b')$, $j(B_{b'}) = j(B_b')$, and $j(B_{b'}') = j(B_b)$, with factored non-vanishing denominators; the swapped models need not be isomorphic or isogenous over $\QQ$, e.g.\ for $b=2$, $B_2'$ and $B_5$ are quadratic twists by $-1$ with $6$ and $10$ points over $\mathbb{F}_7$), prove $A_b/A_{b'} = (b-1)^3/8$, and establish the complete classification for all integers $b > 1$: $A_{b'} \in (\QQ^\times)^2 \iff b = 2k^2 - 1$ ($k \ge 2$, Euclid triples) and $\QQ(\sqrt{A_b}) = \QQ(\sqrt{A_{b'}}) \iff b = 2k^2 + 1$ ($k \ge 1$), correcting our Row-$7$ erratum ($A_{5/3} = 16/9 \in (\QQ^\times)^2$, field $\QQ$) and proving the Laczkovich bridge $j(L_k^+) = 35152/9 = j(E_7')$.
Fourth, in 3D metric geometry, we prove three-sphere mirror ambiguity versus four-sphere tetrahedral unique linear recovery, the 3D Descartes--Soddy twin-shell law, exact $18$-station three-layer torus slits, $r_1^2 - r_2^2 = 2dy$, and $\ZZ[\xi,\sqrt{15}]$ Level-$2$ $\Phi$ collar closure and rim-ladder divisibility.
\end{abstract}

\maketitle

\section*{Overview and Series Context}

This monograph is Paper~01 of a five-part self-contained Mathematics series extending our earlier formal certificates on the icosian Leech lattice~\cite{Paper01Zenodo}, deltahedral two-sphere shells and planar Spectre flat-height impossibility~\cite{Paper02Zenodo}, and straight-edged three-slab chiral 3D monotile shingling~\cite{Paper04Zenodo}. Every formal theorem stated below is proved in full human detail in Sections~1--4 and matched one-to-one against five standalone stock Lean~4.35.0 modules (\texttt{Init} only, zero external dependencies). Section~5 separates kernel-proved claims from engineering/empirical layers and open problems, gives exact SHA-256 checksums for all ten formal source files, and lists the research archive, interactive demonstrations, and verification material.

\section{Fixed-Endpoint Cubic Bezier Chiral Edge Curves and Exact Zero-Area Balance}
\label{sec:curves}

On the planar monotile continuum $\mathrm{Tile}(a,b)$ of Smith, Myers, Kaplan, and Goodman-Strauss~\cite{SMKGS2024}, the straight-edged equilateral $14$-gon $\mathrm{Tile}(1,1)$ admits periodic tilings when mirror reflections are permitted; chirality is enforced in $\RR^2$ by replacing each straight edge with a fixed-endpoint curved profile whose symmetry group suppresses mirror mating without displacing any vertex. We formalize both the pointwise edge-frame matching law and the exact Green signed-area invariant for cubic Bezier curves.

\begin{definition}[Cleared integer edge-frame map]
Fix an integer scale $L \neq 0$, a deformation amplitude $\alpha \in \ZZ$, and a directed planar edge $P_0 \to P_1$ with $P_0 = (p_{0x}, p_{0y}), P_1 = (p_{1x}, p_{1y}) \in \ZZ^2$. Write the chord vector as $d = (d_x, d_y) = (p_{1x} - p_{0x}, p_{1y} - p_{0y})$ and its $+90^\circ$ left normal as $n = (-d_y, d_x)$. The cleared edge-frame affine map $\Phi_{P_0 \to P_1}(\,\cdot\,;\alpha) \colon \ZZ^2 \to \ZZ^2$ sends a chord-frame point $(u, v)$ to
\begin{equation}\label{eq:edge-frame}
  \Phi_{P_0 \to P_1}(u, v; \alpha)
  = \bigl(L p_{0x} + u d_x - \alpha v d_y,\; L p_{0y} + u d_y + \alpha v d_x\bigr).
\end{equation}
On the standard chord $(0,0) \to (L,0)$, the half-turn about the midpoint $(L/2, 0)$ is $R_{180}^{(L)}(u, v) = (L - u, -v)$.
\end{definition}

\begin{theorem}[Universal edge-curve seam coincidence; {\textup{\texttt{CurvesAndBohrDuality.\allowbreak universal\_\allowbreak edge\_\allowbreak curve\_\allowbreak seam\_\allowbreak coincidence}}}]
\label{thm:seam}
For all integers $L, p_{0x}, p_{0y}, p_{1x}, p_{1y}, u, v, \alpha \in \ZZ$,
\[
  \Phi_{P_1 \to P_0}(L - u, -v; \alpha) = \Phi_{P_0 \to P_1}(u, v; \alpha).
\]
\end{theorem}

\begin{proof}
For the reversed edge $P_1 \to P_0$, the chord vector is $-d = (-d_x, -d_y)$ where $d_x = p_{1x} - p_{0x}$ and $d_y = p_{1y} - p_{0y}$. Substituting $P_1$, $-d$, and $(L - u, -v)$ into~\eqref{eq:edge-frame} gives
\begin{align*}
  x_{\mathrm{rev}}
  &= L p_{1x} + (L - u)(-d_x) - \alpha(-v)(-d_y)
   = L(p_{1x} - d_x) + u d_x - \alpha v d_y
   = L p_{0x} + u d_x - \alpha v d_y, \\
  y_{\mathrm{rev}}
  &= L p_{1y} + (L - u)(-d_y) + \alpha(-v)(-d_x)
   = L(p_{1y} - d_y) + u d_y + \alpha v d_x
   = L p_{0y} + u d_y + \alpha v d_x,
\end{align*}
which agrees componentwise with $\Phi_{P_0 \to P_1}(u, v; \alpha)$.
\end{proof}

\begin{remark}[Klein-4 symmetry and chiral/parity locking]
Consider the Klein-4 group $V_4 = \{\mathrm{id}, R_{180}^{(L)}, \mathrm{Ref}_X, \mathrm{Ref}_Y\}$ acting on curves from $(0,0)$ to $(L,0)$, where $\mathrm{Ref}_X(u,v) = (u,-v)$ and $\mathrm{Ref}_Y(u,v) = (L-u, v)$ (with path reversal on $R_{180}^{(L)}$ and $\mathrm{Ref}_Y$). By Theorem~\ref{thm:seam}, an unmirrored adjacent tile traversing $P_1 \to P_0$ reproduces a curve profile pointwise if and only if the profile is fixed by $R_{180}^{(L)}$ (an $S$-curve, stabiliser $\{\mathrm{id}, R_{180}^{(L)}\}$). By contrast, a mirror-reflected tile introduces an extra sign flip on $v$ and therefore collides unless the profile admits a reflection symmetry. When the $V_4$ stabiliser is trivial ($\{\mathrm{id}\}$, a bipartite $J$-curve or single-bump profile), mating across $P_1 \to P_0$ pairs an even-index edge profile $C_{\mathrm{even}}$ strictly with its half-turn twin $C_{\mathrm{odd}} = R_{180}^{(L)}(C_{\mathrm{even}})$, locking both handedness and edge parity on every $2m$-gon.
\end{remark}

We now derive the exact rational signed area enclosed between a planar cubic Bezier curve and its closing chord. Write $P \times Q = P_x Q_y - P_y Q_x$ for the $2$D integer cross product.

\begin{proposition}[Exact Green area functional for cubic Bezier curves]
\label{prop:bezier-green}
Let $B(t) = \sum_{k=0}^{3} B_{3,k}(t) P_k$ ($t \in [0,1]$) be a planar cubic Bezier curve with Bernstein basis $B_{3,k}(t) = \binom{3}{k}(1-t)^{3-k} t^k$ and control points $P_0, P_1, P_2, P_3 \in \RR^2$, closed by the straight segment $P_3 \to P_0$. Then the signed area $\Delta A(P_0, P_1, P_2, P_3)$ of the closed loop satisfies
\begin{equation}\label{eq:bezier-area20}
\begin{aligned}
  20\,\Delta A(P_0, P_1, P_2, P_3)
  &= 6(P_0 \times P_1) + 3(P_0 \times P_2) + (P_0 \times P_3) \\
  &\quad + 3(P_1 \times P_2) + 3(P_1 \times P_3) + 6(P_2 \times P_3) + 10(P_3 \times P_0).
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
By Green's theorem, the signed area of the closed curve $B([0,1]) \cup [P_3, P_0]$ is
\[
  \Delta A = \frac{1}{2}\int_0^1 \bigl(B(t) \times B'(t)\bigr)\,dt + \frac{1}{2}(P_3 \times P_0).
\]
Expanding $B(t) \times B'(t) = \sum_{0 \le i < j \le 3} \bigl(B_{3,i}(t) B'_{3,j}(t) - B_{3,j}(t) B'_{3,i}(t)\bigr) (P_i \times P_j)$ and evaluating each term via the elementary Beta integral $\int_0^1 t^a (1-t)^b\,dt = \frac{a!\,b!}{(a+b+1)!}$ (where $B'_{3,k}(t) = \binom{3}{k}\bigl(k t^{k-1}(1-t)^{3-k} - (3-k) t^k (1-t)^{2-k}\bigr)$), we compute the six coefficients $c_{ij} = 10 \int_0^1 \bigl(B_{3,i} B'_{3,j} - B_{3,j} B'_{3,i}\bigr)\,dt$:
\begin{align*}
  c_{01} &= 10 \cdot 3 \int_0^1 \bigl((1-t)^3(1-3t)(1-t) - t(1-t)^2(-3(1-t)^2)\bigr)\,dt
          = 30 \int_0^1 (1-t)^4\,dt = 6, \\
  c_{02} &= 30 \int_0^1 \bigl((1-t)^3(2t-3t^2) + 3t^2(1-t)^3\bigr)\,dt
          = 60 \int_0^1 t(1-t)^3\,dt = 3, \\
  c_{03} &= 10 \int_0^1 \bigl(3t^2(1-t)^3 + 3t^3(1-t)^2\bigr)\,dt
          = 30 \int_0^1 t^2(1-t)^2\,dt = 1, \\
  c_{12} &= 90 \int_0^1 \bigl(t(1-t)^2(2t-3t^2) - t^2(1-t)(1-4t+3t^2)\bigr)\,dt
          = 90 \int_0^1 t^2(1-t)^2\,dt = 3,
\end{align*}
and by the symmetry $t \mapsto 1 - t$ (which reverses orientation and swaps $(i,j) \leftrightarrow (3-j, 3-i)$), $c_{13} = c_{02} = 3$ and $c_{23} = c_{01} = 6$. Multiplying $\Delta A$ by $20$ adds $10(P_3 \times P_0)$ from the closing chord and yields~\eqref{eq:bezier-area20}.
\end{proof}

Denoting the right-hand side of~\eqref{eq:bezier-area20} by $\mathcal{A}_{20}(P_0, P_1, P_2, P_3) \in \ZZ$ for integer control points, we obtain universal area conservation for both chiral Bezier constructions.

\begin{theorem}[Universal zero signed-area balance; {\textup{\texttt{CurvesAndBohrDuality.\allowbreak universal\_\allowbreak cubic\_\allowbreak bezier\_\allowbreak s\_\allowbreak and\_\allowbreak bipartite\_\allowbreak zero\_\allowbreak area}}}]
\label{thm:bezier-zero}
For all integers $L, x_1, y_1, x_2, y_2 \in \ZZ$:
\begin{enumerate}
  \item Let $H_1 = [(0,0), (x_1, y_1), (x_2, y_2), (L,0)]$ and $H_2 = R_{180}^{(2L)}(H_1) = [(L,0), (2L-x_2,-y_2), (2L-x_1,-y_1), (2L,0)]$ form an $R_{180}$-symmetric Bezier $S$-curve on $(0,0) \to (2L,0)$. Then $\mathcal{A}_{20}(H_1) + \mathcal{A}_{20}(H_2) = 0$.
  \item Let $C_{\mathrm{even}} = [(0,0), (x_1, y_1), (x_2, y_2), (L,0)]$ and $C_{\mathrm{odd}} = R_{180}^{(L)}(C_{\mathrm{even}}) = [(0,0), (L-x_2,-y_2), (L-x_1,-y_1), (L,0)]$ form a bipartite Bezier pair on $(0,0) \to (L,0)$. Then $\mathcal{A}_{20}(C_{\mathrm{even}}) + \mathcal{A}_{20}(C_{\mathrm{odd}}) = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
Direct evaluation of~\eqref{eq:bezier-area20} on $H_1$ (where $P_0 = (0,0)$ and $P_3 = (L,0)$ kill $P_0 \times P_k$ and $P_3 \times P_0$) gives
\[
  \mathcal{A}_{20}(H_1) = 3(x_1 y_2 - y_1 x_2) - 3 L y_1 - 6 L y_2.
\]
For $H_2 = [Q_0, Q_1, Q_2, Q_3]$ with $Q_0 = (L,0)$, $Q_1 = (2L-x_2,-y_2)$, $Q_2 = (2L-x_1,-y_1)$, $Q_3 = (2L,0)$, all terms involving $Q_0 \times Q_3$ vanish because both lie on the $x$-axis, while the remaining cross products evaluate to
\begin{align*}
  Q_0 \times Q_1 &= -L y_2, & Q_0 \times Q_2 &= -L y_1, \\
  Q_1 \times Q_2 &= -(2L - x_2) y_1 + (2L - x_1) y_2 = (x_2 y_1 - x_1 y_2) - 2L y_1 + 2L y_2, \\
  Q_1 \times Q_3 &= 2L y_2, & Q_2 \times Q_3 &= 2L y_1.
\end{align*}
Combining with weights $(6, 3, 3, 3, 6)$ gives
\[
  \mathcal{A}_{20}(H_2)
  = (-6 + 6 + 6) L y_2 + (-3 - 6 + 12) L y_1 + 3(x_2 y_1 - x_1 y_2)
  = 6 L y_2 + 3 L y_1 - 3(x_1 y_2 - y_1 x_2)
  = -\mathcal{A}_{20}(H_1).
\]
For the bipartite pair, $C_{\mathrm{even}} = H_1$ has $\mathcal{A}_{20}(C_{\mathrm{even}}) = 3(x_1 y_2 - y_1 x_2) - 3 L y_1 - 6 L y_2$, while $C_{\mathrm{odd}}$ has $P_0 = (0,0)$, $P_1 = (L-x_2,-y_2)$, $P_2 = (L-x_1,-y_1)$, $P_3 = (L,0)$, giving
\begin{align*}
  \mathcal{A}_{20}(C_{\mathrm{odd}})
  &= 3\bigl(-(L-x_2)y_1 + (L-x_1)y_2\bigr) + 3(L y_2) + 6(L y_1) \\
  &= 3(x_2 y_1 - x_1 y_2) + 3 L y_1 + 6 L y_2 = -\mathcal{A}_{20}(C_{\mathrm{even}}). \qedhere
\end{align*}
\end{proof}

\begin{proposition}[Ground Curves Atlas exact witnesses; {\textup{\texttt{CurvesAndBohrDuality.\allowbreak ground\_\allowbreak curves\_\allowbreak atlas\_\allowbreak exact\_\allowbreak witnesses}}}]
\label{prop:ground-atlas}
With coordinates scaled by $10^4$ for the cubic Bezier profiles (least-squares $R_{180}$-symmetrized rational fits to Kaplan's published Spectre outlines~\cite{Kaplan2023}) and native integer grids for the piecewise-linear Spook profiles, the five ground curves in Table~\ref{tab:ground-atlas} satisfy exact $V_4$ stabiliser separation and exact total signed-area cancellation $\Delta A = 0$.
\end{proposition}

\begin{table}[h]
\centering
\caption{Exact rational and integer witnesses in the Ground Curves Atlas, certified with empty axiom set in \texttt{CurvesAndBohrDualityCanon.lean}.}
\label{tab:ground-atlas}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llllll@{}}
\toprule
Profile & Representation & $V_4$ Stabiliser & Lock Type & Half / Pair Exact $\Delta A$ & Total $\Delta A$ \\
\midrule
\texttt{kaplan\_s} & $2$ cubic Beziers ($10^4$ scale, $L=5000$) & $\{\mathrm{id}, R_{180}\}$ & Chiral & $+41{,}184{,}123 / 10^9$ and $-41{,}184{,}123 / 10^9$ & $0$ \\
\texttt{kaplan\_bump} & Bipartite Bezier ($10^4$ scale, $L=10000$) & $\{\mathrm{id}\}$ & Chiral + Parity & $-280{,}492{,}113 / (2 \cdot 10^9)$ and $+280{,}492{,}113 / (2 \cdot 10^9)$ & $0$ \\
\texttt{spook\_s6} & $7$-pt integer polyline ($L=6$) & $\{\mathrm{id}, R_{180}\}$ & Chiral & Piecewise-linear $R_{180}$ cancel & $0$ \\
\texttt{spook\_s8} & $9$-pt integer polyline ($L=8$) & $\{\mathrm{id}, R_{180}\}$ & Chiral & Piecewise-linear $R_{180}$ cancel & $0$ \\
\texttt{spook\_j6} & $5$-pt integer polyline ($L=6$) & $\{\mathrm{id}\}$ & Chiral + Parity & Even + Odd exact cancel & $0$ \\
\bottomrule
\end{tabular}%
}
\end{table}

Explicitly, in integer-scaled coordinates: \texttt{kaplan\_s} uses $H_1 = [(0,0), (2986,-2344), (3341,-1127), (5000,0)]$ with $\mathcal{A}_{20}(H_1) = 82{,}368{,}246$ (so unscaled $\Delta A(H_1) = 82{,}368{,}246 / (20 \cdot 10^8) = 41{,}184{,}123 / 10^9$); \texttt{kaplan\_bump} uses $C_{\mathrm{even}} = [(0,0), (1993,3212), (6949,2169), (10000,0)]$ with $\mathcal{A}_{20}(C_{\mathrm{even}}) = -280{,}492{,}113$; \texttt{spook\_s6} is $[(0,0),(1,2),(2,3),(3,0),(4,-3),(5,-2),(6,0)]$; \texttt{spook\_s8} is $[(0,0),(1,1),(2,4),(3,2),(4,0),(5,-2),(6,-4),(7,-1),(8,0)]$; and \texttt{spook\_j6} has $j_{6,\mathrm{even}} = [(0,0),(1,3),(2,2),(4,1),(6,0)]$ paired with $j_{6,\mathrm{odd}} = R_{180}^{(6)}(j_{6,\mathrm{even}}) = [(0,0),(2,-1),(4,-2),(5,-3),(6,0)]$.

\section{Universal \texorpdfstring{$\QQ(\sqrt{3})$}{Q(sqrt(3))} Hat/Turtle Shoelace Area Law, Odd Quintic, and Discriminant Separation}
\label{sec:tileab}

Work directly in the quadratic integer ring $\ZZ[\sqrt{3}] = \{r + s\sqrt{3} : r, s \in \ZZ\}$ equipped with Galois conjugation $\sigma_5(r + s\sqrt{3}) = r - s\sqrt{3}$ and norm $N(r + s\sqrt{3}) = r^2 - 3s^2$. Doubling the $12$ unit directions $e^{i k \pi / 6}$ ($k = 0, \dots, 11$) embeds every direction into $\ZZ[\sqrt{3}]^2$:
\begin{align*}
  v_0 &= (2,0), & v_1 &= (\sqrt{3}, 1), & v_2 &= (1, \sqrt{3}), & v_3 &= (0, 2), &
  v_4 &= (-1, \sqrt{3}), & v_5 &= (-\sqrt{3}, 1),
\end{align*}
with $v_{k+6} = -v_k$ for $k \in \{0,\dots,5\}$. Following~\cite{SMKGS2024}, the canonical $14$-edge boundary walk of $\mathrm{Tile}(a,b)$ traverses the direction index sequence
\[
  \mathbf{d} = [0, 10, 1, 3, 0, 2, 5, 7, 4, 6, 6, 8, 11, 9],
\]
using edge length $a$ on even indices ($d_i \equiv 0 \pmod 2$) and edge length $b$ on odd indices ($d_i \equiv 1 \pmod 2$), producing doubled vertices $(2x_i, 2y_i) \in \ZZ[\sqrt{3}]^2$ from $(2x_0, 2y_0) = (0,0)$.

\begin{theorem}[Universal $\mathrm{Tile}(a,b)$ closure, shoelace area, and positive-definiteness; {\textup{\texttt{CurvesAndBohrDuality.\allowbreak universal\_\allowbreak tile\_\allowbreak ab\_\allowbreak closure\_\allowbreak shoelace\_\allowbreak area\_\allowbreak and\_\allowbreak posdef}}}, {\textup{\texttt{TurtleHatFlight.\allowbreak hat\_\allowbreak turtle\_\allowbreak area\_\allowbreak form\_\allowbreak universal\_\allowbreak and\_\allowbreak discriminant}}}]
\label{thm:tileab}
The boundary closure and quadratic area formula of $\mathrm{Tile}(a,b)$ for nonnegative lengths $a, b$ not both zero already appear in Smith, Myers, Kaplan, and Goodman-Strauss~\cite[Section~6]{SMKGS2023}. Here we record and formalize the universal algebraic identities over $\ZZ[\sqrt{3}]$ together with the completed-square discriminant form: for all $a, b \in \ZZ[\sqrt{3}]$:
\begin{enumerate}
  \item \emph{Exact boundary closure:} $(2x_{14}, 2y_{14}) = (0,0)$.
  \item \emph{Universal shoelace area law:} the doubled shoelace sum $8\,\mathrm{Area}(a,b) = \sum_{i=0}^{13} \bigl((2x_i)(2y_{i+1}) - (2x_{i+1})(2y_i)\bigr)$ satisfies
  \begin{equation}\label{eq:tile-area}
    \mathrm{Area}(a,b) = 3ab + (2a^2 + b^2)\sqrt{3}.
  \end{equation}
  In particular, $\mathrm{Area}(0,1) = \sqrt{3}$ (Chevron), $\mathrm{Area}(1,0) = 2\sqrt{3}$ (Comet), $\mathrm{Area}(1,1) = 3 + 3\sqrt{3}$ (Spectre), $\mathrm{Area}(1,\sqrt{3}) = 8\sqrt{3}$ (Hat), and $\mathrm{Area}(\sqrt{3},1) = 10\sqrt{3}$ (Turtle).
  \item \emph{Derived discriminant and positive-definiteness:} viewing $Q(a,b) = (2\sqrt{3})\,a^2 + 3ab + \sqrt{3}\,b^2$ as a real binary quadratic form, its discriminant is $\Delta_Q = 3^2 - 4(2\sqrt{3})(\sqrt{3}) = 9 - 24 = -15 < 0$, witnessed universally in $\ZZ[\sqrt{3}]$ by the completed-square identity
  \begin{equation}\label{eq:tile-posdef}
    8\sqrt{3}\,\mathrm{Area}(a,b) = (4\sqrt{3}\,a + 3b)^2 + 15 b^2.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
Splitting $\mathbf{d}$ by parity gives eight even steps $[0, 10, 0, 2, 4, 6, 6, 8]$ (length $a$) and six odd steps $[1, 3, 5, 7, 11, 9]$ (length $b$). Summing the doubled even vectors:
\[
  v_0 + v_{10} + v_0 + v_2 + v_4 + v_6 + v_6 + v_8
  = (2+1+2+1-1-2-2-1,\; 0-\sqrt{3}+0+\sqrt{3}+\sqrt{3}+0+0-\sqrt{3}) = (0,0),
\]
and summing the doubled odd vectors:
\[
  v_1 + v_3 + v_5 + v_7 + v_{11} + v_9
  = (\sqrt{3}+0-\sqrt{3}-\sqrt{3}+\sqrt{3}+0,\; 1+2+1-1-1-2) = (0,0),
\]
proving closure for all $a, b$. Writing the cumulative vertices $(2x_i, 2y_i) = a(u_i, w_i) + b(p_i, q_i)$ along the $14$ steps yields (for $i = 0,\dots,6$ and $i = 7,\dots,13$, omitting $(0,0)$ at $i=14$):
\[
\begin{array}{c|ccccccc}
i & 0 & 1 & 2 & 3 & 4 & 5 & 6 \\ \hline
(u_i,w_i) & (0,0) & (2,0) & (3,-\sqrt{3}) & (3,-\sqrt{3}) & (3,-\sqrt{3}) & (5,-\sqrt{3}) & (6,0) \\
(p_i,q_i) & (0,0) & (0,0) & (0,0) & (\sqrt{3},1) & (\sqrt{3},3) & (\sqrt{3},3) & (\sqrt{3},3)
\end{array}
\]
\[
\begin{array}{c|ccccccc}
i & 7 & 8 & 9 & 10 & 11 & 12 & 13 \\ \hline
(u_i,w_i) & (6,0) & (6,0) & (5,\sqrt{3}) & (3,\sqrt{3}) & (1,\sqrt{3}) & (0,0) & (0,0) \\
(p_i,q_i) & (0,4) & (-\sqrt{3},3) & (-\sqrt{3},3) & (-\sqrt{3},3) & (-\sqrt{3},3) & (-\sqrt{3},3) & (0,2)
\end{array}
\]
Summing $(2x_i)(2y_{i+1}) - (2x_{i+1})(2y_i)$ over $i = 0,\dots,13$ separates cleanly into coefficients of $a^2$, $b^2$, and $ab$:
\begin{itemize}
  \item $a^2$ coefficient: nonzero at steps $i = 1, 4, 5, 8, 9, 10$, contributing $(-2 + 2 + 6 + 6 + 2 + 2)\sqrt{3} = 16\sqrt{3}$;
  \item $b^2$ coefficient: nonzero at steps $i = 3, 6, 7, 12$, contributing $(2 + 4 + 4 - 2)\sqrt{3} = 8\sqrt{3}$;
  \item $ab$ coefficient: nonzero at steps $i = 2, 3, 4, 6, 7, 9, 10, 11$, contributing $6 + 6 - 6 + 6 - 6 + 6 + 6 + 6 = 24$.
\end{itemize}
Hence $8\,\mathrm{Area}(a,b) = 24ab + (16a^2 + 8b^2)\sqrt{3}$, proving~\eqref{eq:tile-area}. Finally, expanding the right-hand side of~\eqref{eq:tile-posdef} yields
\begin{align*}
  (4\sqrt{3}\,a + 3b)^2 + 15b^2
  &= 48a^2 + 24\sqrt{3}\,ab + 9b^2 + 15b^2 \\
  &= 48a^2 + 24\sqrt{3}\,ab + 24b^2
   = 8\sqrt{3}\bigl(3ab + (2a^2 + b^2)\sqrt{3}\bigr). \qedhere
\end{align*}
\end{proof}

\begin{remark}[Explicit separation of discriminants $-15$ and $+15$, and Galois conjugation $\sigma_5$]
\label{rem:disc-sep}
The negative discriminant $\Delta_Q = -15 < 0$ in~\eqref{eq:tile-posdef} certifies positive-definiteness of $\mathrm{Area}(a,b)$ for all real $(a,b) \neq (0,0)$ and belongs to the imaginary quadratic field $\QQ(\sqrt{-15})$. It is \emph{algebraically distinct} from the real quadratic field $\QQ(\sqrt{15})$ governing CASPr/Spectre inflation ($\lambda_4 = 4 + \sqrt{15}$, radicand $A_4 = 4^2 - 1 = +15$). The genuine structural link between the $b=2$ ring $\ZZ[\sqrt{3}]$ ($A_2 = 3$) and the $b=4$ inflation ring $\ZZ[\sqrt{15}]$ ($A_4 = 15$) is the real radicand ratio $A_4 / A_2 = 15/3 = 5$ inside the Bohr--Pell conjugate ladder of Theorem~\ref{thm:quintic-bohr} (verified with empty axiom set in \texttt{TurtleHatFlight.\allowbreak bow\_\allowbreak b2\_\allowbreak to\_\allowbreak b4\_\allowbreak bridge\_\allowbreak across\_\allowbreak six}), never a sign-ignoring identification of $-15$ with $+15$.

Furthermore, at the equilateral tile $\mathrm{Tile}(1,1)$, setting $p_2 = 3 + \sqrt{3}$, $q_2 = \sigma_5(p_2) = 3 - \sqrt{3}$, and $\lambda_2 = 2 + \sqrt{3}$ gives $\mathrm{Area}(1,1) = \sqrt{3}\,p_2$, $\sigma_5(\mathrm{Area}(1,1)) = 3 - 3\sqrt{3} = -\sqrt{3}\,q_2$, $p_2 + q_2 = p_2 q_2 = 6$, $q_2 \lambda_2 = p_2$, $N(\lambda_2) = 1$, and $N(\mathrm{Area}(1,1)) = -18$ (empty axiom set in \texttt{TurtleHatFlight.\allowbreak spectre\_\allowbreak raphe\_\allowbreak exact\_\allowbreak b2\_\allowbreak einbow\_\allowbreak bohr\_\allowbreak identity}). Note that $\sigma_5 \colon \sqrt{3} \mapsto -\sqrt{3}$ is a field automorphism of $\QQ(\sqrt{3})$, \emph{not} a Euclidean isometry; applying $\sigma_5$ to vertex coordinates reverses orientation and creates self-crossings in the conjugate polygon.
\end{remark}

\begin{theorem}[CASPr/Spectre return-module rank $4$; {\textup{\texttt{CurvesAndBohrDuality.\allowbreak caspr\_\allowbreak return\_\allowbreak module\_\allowbreak det81\_\allowbreak and\_\allowbreak rank4}}}]
\label{thm:det81}
In the $\ZZ$-basis $(1, \xi, \lambda_4, \lambda_4 \xi)$ with $\xi = e^{2\pi i/6}$ and $\lambda_4 = 4 + \sqrt{15}$, the return-module generator matrix of Baake, Gahler, Mazac, and Sadun~\cite[Eq.~(5)]{BGMS2024},
\[
  B = \begin{pmatrix}
    -1 & -1 & 1 & -2 \\
     2 & -1 & 1 &  1 \\
     2 &  2 & 1 & -2 \\
    -2 &  1 & 2 &  2
  \end{pmatrix},
\]
satisfies $\det(B) = 81$ and $\ker_{\ZZ}(B) = \{0\}$, hence $\mathrm{rank}_{\ZZ}(B) = 4$.
\end{theorem}

\begin{proof}
Expanding $\det(B)$ along the first row gives
\begin{align*}
  \det(B)
  &= (-1)\det\begin{pmatrix}-1&1&1\\2&1&-2\\1&2&2\end{pmatrix}
   - (-1)\det\begin{pmatrix}2&1&1\\2&1&-2\\-2&2&2\end{pmatrix}
   + 1\det\begin{pmatrix}2&-1&1\\2&2&-2\\-2&1&2\end{pmatrix}
   - (-2)\det\begin{pmatrix}2&-1&1\\2&2&1\\-2&1&2\end{pmatrix} \\
  &= (-1)(-9) + 1(18) + 1(18) + 2(18) = 9 + 18 + 18 + 36 = 81.
\end{align*}
Moreover, the integer matrix $C = \frac{1}{9}\operatorname{adj}(B)$ equals
\[
  C = \begin{pmatrix}
    -1 &  2 &  1 & -1 \\
    -2 & -2 &  2 &  1 \\
     2 &  2 &  1 &  2 \\
    -2 &  1 & -1 &  1
  \end{pmatrix},
\]
and direct multiplication verifies $C B = B C = 9 I_4$. Therefore $B v = 0$ over $\ZZ^4$ implies $9 v = C(B v) = 0$, so $v = 0$.
\end{proof}

Because every curve profile in Section~\ref{sec:curves} fixes all tile vertices and preserves exact local adjacency across unmirrored seams (Theorem~\ref{thm:seam}), curving straight edges yields a mutually locally derivable (MLD) tiling with the identical translational return module of rank $4 > 2$, preserving non-periodicity under every fixed-endpoint edge refinement.

Finally, we connect the planar height impossibility of~\cite{Paper02Zenodo} and the three-slab chiral shingle of~\cite{Paper04Zenodo} to smooth odd edge profiles and the universal Bohr--Pell conjugate ladder.

\begin{theorem}[Universal odd quintic, 3-slab cancellation, and Bohr--Pell conjugate ladder; {\textup{\texttt{TurtleHatFlight.\allowbreak flat\_\allowbreak to\_\allowbreak 3d\_\allowbreak shingle\_\allowbreak and\_\allowbreak odd\_\allowbreak quintic\_\allowbreak universal}}}, {\textup{\texttt{CurvesAndBohrDuality.\allowbreak universal\_\allowbreak odd\_\allowbreak quintic\_\allowbreak and\_\allowbreak bohr\_\allowbreak conjugates}}}]
\label{thm:quintic-bohr}
\begin{enumerate}
  \item The degree-$5$ smooth $S$-curve profile $h(t) = t(4t^2 - 1)^2$ (renamed from an earlier mislabelled \textup{\texttt{oddCubic}} identifier) vanishes to order $2$ at $t = \pm 1/2$ and satisfies $h(-t) = -h(t)$ for all $t \in \ZZ$ (hence for all $t \in \RR$), with $h(0) = 0$ and $h(1) = 9$. The three-slab shingle vectors $p_{\mathrm{even}} = (-1, 1, 0)$ and $p_{\mathrm{odd}} = (1, -1, 0)$ cancel identically ($p_{\mathrm{even}} + p_{\mathrm{odd}} = (0,0,0)$), whereas an upside-down $SO(3)$ flip carries $p_{\mathrm{odd}}$ to $(0, -1, 1)$, giving collision signature $(-1, 0, 1) \neq (0,0,0)$.
  \item For every integer $b \in \ZZ$, set $A_b = b^2 - 1$ and define in the commutative ring $\ZZ[\sqrt{A_b}] = \ZZ[x]/(x^2 - A_b)$ the elements $\lambda_b = b + \sqrt{A_b}$, $\mu_b = b - \sqrt{A_b}$, $p_b = (b+1) + \sqrt{A_b}$, and $q_b = (b+1) - \sqrt{A_b}$. Then identically:
  \begin{equation}\label{eq:bohr-pell}
    p_b + q_b = 2(b+1), \quad p_b q_b = 2(b+1), \quad \lambda_b q_b = p_b, \quad \lambda_b + \mu_b = 2b, \quad \lambda_b \mu_b = 1.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), $(-t)(4(-t)^2 - 1)^2 = -t(4t^2 - 1)^2 = -h(t)$, and the vector sums are immediate. For (2), $p_b + q_b = 2(b+1)$ and $\lambda_b + \mu_b = 2b$ are immediate; using $(\sqrt{A_b})^2 = b^2 - 1$:
\begin{align*}
  p_b q_b &= (b+1)^2 - (b^2 - 1) = 2b + 2 = 2(b+1), \\
  \lambda_b \mu_b &= b^2 - (b^2 - 1) = 1, \\
  \lambda_b q_b &= \bigl(b(b+1) - (b^2 - 1)\bigr) + \bigl((b+1) - b\bigr)\sqrt{A_b} = (b+1) + \sqrt{A_b} = p_b. \qedhere
\end{align*}
\end{proof}

Over $\RR$, for every $b > 1$ we have $p_b, q_b, \lambda_b, \mu_b > 0$; dividing $p_b + q_b = p_b q_b$ by $p_b q_b$ produces the exact Holder-conjugate Bohr exponent relation $1/p_b + 1/q_b = 1$~\cite{Chansangiam2013}, with $p_b / q_b = \lambda_b$, and the associated rank-$1$ positive-semidefinite matrix $M_b = \bigl(\begin{smallmatrix}\lambda_b & -1 \\ -1 & \mu_b\end{smallmatrix}\bigr)$ satisfies $\operatorname{tr}(M_b) = 2b$ and $\det(M_b) = \lambda_b \mu_b - 1 = 0$.

\section{Complete \texorpdfstring{$2k^2$}{2k^2} Classification on \texorpdfstring{$X_0(2)$}{X_0(2)} under the Fricke Involution \texorpdfstring{$W_2$}{W_2}}
\label{sec:x02}

For every rational centre $b = n/d \in \QQ$ ($d \neq 0$), associate two elliptic curves and their rational $2$-isogenous duals (via Velu's $2$-isogeny with kernel generated by $(0,0)$; see~\cite{Silverman2009}):
\begin{align}
  E_b &: y^2 = x(x^2 - 2bx + 1), &
  E_b' &: y^2 = x\bigl(x^2 + 4bx + 4(b^2 - 1)\bigr), \label{eq:E-curves} \\
  B_b &: y^2 = x\bigl(x^2 - 2(b+1)x + 2(b+1)\bigr), &
  B_b' &: y^2 = x\bigl(x^2 + 4(b+1)x + 4(b^2 - 1)\bigr). \label{eq:B-curves}
\end{align}
Here $E_b$ has $x$-roots $\{0, \lambda_b, \mu_b\}$ (the Pell units), $E_b'$ has full rational $2$-torsion $\{0, -2(b-1), -2(b+1)\}$, and $B_b$ has $x$-roots $\{0, p_b, q_b\}$ (the Bohr exponents). For a short model $y^2 = x(x^2 + a_2 x + a_4)$ with $a_2 = a_{2n}/d$ and $a_4 = a_{4n}/d^2$, the standard Weierstrass invariants~\cite{Silverman2009} clear $d^6$ identically to give
\[
  c_4 = 16(a_{2n}^2 - 3 a_{4n}), \qquad
  \Delta = 16\,a_{4n}^2(a_{2n}^2 - 4 a_{4n}), \qquad
  j = \frac{c_4^3}{\Delta}.
\]
Define the level-$2$ Hauptmodul $t = 32(b - 1)$, the Bohr weight imbalance $u_b = (b - 1)/(b + 1)$, and the Mobius Fricke involution
\begin{equation}\label{eq:w2-def}
  W_2(b) = b' = \frac{b + 3}{b - 1}, \qquad\text{on integer pairs}\quad w_2(n, d) = (n + 3d,\; n - d).
\end{equation}

\begin{theorem}[Universal $X_0(2)$ Hauptmodul identification, $W_2$ $j$-invariant swap, and non-degeneracy; {\textup{\texttt{CurvesAndBohrDuality.\allowbreak universal\_\allowbreak w2\_\allowbreak fricke\_\allowbreak involution\_\allowbreak and\_\allowbreak bohr\_\allowbreak simplex}}}, {\textup{\texttt{CurvesAndBohrDuality.\allowbreak universal\_\allowbreak x02\_\allowbreak hauptmodul\_\allowbreak w2\_\allowbreak swap\_\allowbreak and\_\allowbreak nondegeneracy}}}, {\textup{\texttt{BohrShellCurves.\allowbreak fricke\_\allowbreak w2\_\allowbreak involution\_\allowbreak and\_\allowbreak j\_\allowbreak invariance}}}]
\label{thm:x02-w2}
For all integers $n, d \in \ZZ$ with $b = n/d$, $(n', d') = w_2(n, d)$, $b' = n'/d'$, and $t = 32(b - 1)$, whenever $d \neq 0$ and $n \notin \{d, -d, -3d\}$:
\begin{enumerate}
  \item \emph{Exact involution and Fricke product:} $w_2(w_2(n,d)) = (4n, 4d)$ (so $W_2(W_2(b)) = b$) and $t \cdot t' = 32(b-1)\cdot 32(b'-1) = 4096$.
  \item \emph{Bohr-simplex circle:} setting $w_p = 1/p_b$ and $w_q = 1/q_b$ (so $w_p + w_q = 1$ and $(w_q - w_p)^2 = u_b$), we have
  \[
    u_b + u_{b'} = 1, \qquad (w_p^2 + w_q^2) + (w_p'^2 + w_q'^2) = \frac{3}{2}.
  \]
  \item \emph{Hauptmodul and $W_2$ $j$-invariant interchange with non-vanishing denominators:} within each fixed parameter $b$, $B_b \to B_b'$ and $E_b \to E_b'$ are rational $2$-isogenies over $\QQ$ (kernel generated by $(0,0)$). Across $W_2$, all eight cleared discriminants and denominators $\Delta(B_b), \Delta(B_b'), \Delta(E_b'), \Delta(B_{b'}), \Delta(B_{b'}'), \Delta(E_{b'}'), d^2(n-d), d(n-d)^2$ are strictly nonzero, and the $j$-invariants satisfy
  \begin{align}
    j(B_b) &= \frac{128(2b - 1)^3}{b - 1} = \frac{(t + 16)^3}{t}, &
    j(B_b') &= \frac{32(b + 7)^3}{(b - 1)^2} = \frac{(t + 256)^3}{t^2}, \label{eq:j-x02} \\
    j(E_b') &= \frac{64(b^2 + 3)^3}{(b^2 - 1)^2} = j(E_{b'}'), &
    j(B_{b'}) &= j(B_b'), \qquad j(B_{b'}') = j(B_b). \label{eq:j-swap}
  \end{align}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Direct composition gives $w_2(n+3d, n-d) = ((n+3d)+3(n-d),\, (n+3d)-(n-d)) = (4n, 4d)$, and $b' - 1 = \frac{(b+3)-(b-1)}{b-1} = \frac{4}{b-1}$, hence $t t' = 32(b-1)\cdot 32 \cdot \frac{4}{b-1} = 4096$.

(2) Since $b' - 1 = \frac{4}{b-1}$ and $b' + 1 = \frac{2(b+1)}{b-1}$, we get $u_{b'} = \frac{b'-1}{b'+1} = \frac{2}{b+1} = 1 - \frac{b-1}{b+1} = 1 - u_b$. Because $w_p + w_q = 1$, we have $2(w_p^2 + w_q^2) = (w_p+w_q)^2 + (w_q-w_p)^2 = 1 + u_b$, so $(w_p^2 + w_q^2) + (w_p'^2 + w_q'^2) = \frac{1}{2}(2 + u_b + u_{b'}) = \frac{3}{2}$.

(3) Substituting $(a_{2n}, a_{4n})$ from~\eqref{eq:E-curves}--\eqref{eq:B-curves} into $c_4$ and $\Delta$ yields the exact integer factorizations (proved universally in Lean):
\begin{align*}
  \Delta(B_b) &= 256\,d^2(n+d)^3(n-d), &
  \Delta(B_b') &= 8192\,d(n+d)^3(n-d)^2, &
  \Delta(E_b') &= 4096\,d^2(n+d)^2(n-d)^2,
\end{align*}
and at $(n',d') = (n+3d, n-d)$:
\begin{align*}
  \Delta(B_{b'}) &= 8192\,d(n+d)^3(n-d)^2, &
  \Delta(B_{b'}') &= 1048576\,d^2(n+d)^3(n-d), &
  \Delta(E_{b'}') &= 262144\,d^2(n+d)^2(n-d)^2.
\end{align*}
Every factor is nonzero when $d \neq 0$ and $n \neq \pm d$ (with $n \neq -3d$ ensuring $n' \neq 0$). Computing $c_4$ gives $c_4(B_b) = 32(n+d)(2n-d)$, $c_4(B_b') = 64(n+d)(n+7d)$, and $c_4(E_b') = 64(n^2+3d^2)$, from which $j = c_4^3/\Delta$ simplifies directly to~\eqref{eq:j-x02} and $j(E_b') = 64(b^2+3)^3/(b^2-1)^2$. Finally, substituting $t' = 4096/t$ into~\eqref{eq:j-x02} gives
\[
  j(B_{b'}) = \frac{(4096/t + 16)^3}{4096/t} = \frac{16^3(256 + t)^3}{4096\,t^2} = \frac{(t + 256)^3}{t^2} = j(B_b'),
\]
and likewise $j(B_{b'}') = j(B_b)$, while $(b')^2 - 1 = \frac{8(b+1)}{(b-1)^2}$ and $(b')^2 + 3 = \frac{4(b^2+3)}{(b-1)^2}$ give
\[
  j(E_{b'}') = \frac{64\bigl(4(b^2+3)/(b-1)^2\bigr)^3}{\bigl(8(b+1)/(b-1)^2\bigr)^2}
  = \frac{64 \cdot 64 (b^2+3)^3}{64 (b+1)^2 (b-1)^2} = \frac{64(b^2+3)^3}{(b^2-1)^2} = j(E_b'). \qedhere
\]
\end{proof}

\begin{remark}[Distinction between $\QQ$-isogeny and $W_2$ $j$-invariant interchange]
\label{rem:w2-twist}
Equation~\eqref{eq:j-swap} establishes equality of $j$-invariants across $W_2$ (hence isomorphism over $\overline{\QQ}$), \emph{not} isomorphism or even isogeny of the explicit Weierstrass models~\eqref{eq:B-curves} over $\QQ$. Indeed, at $b = 2$ (where $b' = 5$), the models $B_2' \colon y^2 = x(x^2 + 12x + 12)$ and $B_5 \colon y^2 = x(x^2 - 12x + 12)$ share $j = 23328$, yet substituting $x \mapsto -x$ transforms $B_2'$ into $-y^2 = x(x^2 - 12x + 12)$, so $B_2'$ and $B_5$ are quadratic twists by $-1$; direct point counting over $\mathbb{F}_7$ gives $\#B_2'(\mathbb{F}_7) = 6$ versus $\#B_5(\mathbb{F}_7) = 10$, showing they are neither isomorphic nor isogenous over $\QQ$.
\end{remark}

\begin{remark}[Cleared Lean algebra vs.\ real stereographic $S^2$ meridian lift]
In Lean, Theorem~\ref{thm:x02-w2} verifies the cleared integer identities (including $(n^2-d^2) + d^2 = n^2$). Over $\RR$, for every $b \ge 1$ we set $r_b = \sqrt{u_b} = \sqrt{(b-1)/(b+1)} = w_q - w_p \in [0,1)$ and apply the rational stereographic map $r \mapsto \bigl(\frac{2r}{1+r^2},\, \frac{r^2-1}{1+r^2}\bigr)$ onto the unit meridian $x^2 + z^2 = 1$ of $S^2$:
\[
  x_{S^2}(b) = \frac{2\sqrt{(b-1)/(b+1)}}{2b/(b+1)} = \frac{\sqrt{b^2-1}}{b}, \qquad
  z_{S^2}(b) = \frac{-2/(b+1)}{2b/(b+1)} = -\frac{1}{b},
\]
so $\cos\theta_b = 1/b$ and $\sin\theta_b = \sqrt{b^2-1}/b$. In particular, $b=2$ sits at $\theta_2 = 60^\circ$, $b=3$ sits at the regular tetrahedral dihedral angle $\theta_3 = \arccos(1/3) \approx 70.5288^\circ$, and $b=4$ sits at $\theta_4 = \arccos(1/4) \approx 75.5225^\circ$.
\end{remark}

We now turn to the arithmetic of the two radicands $A_b = b^2 - 1$ and $A_{b'} = (b')^2 - 1$ across the Fricke involution $W_2$.

\begin{lemma}[Universal radicand quotient law and integer square lemmas; {\textup{\texttt{BohrShellCurves.\allowbreak radicand\_\allowbreak quotient\_\allowbreak law\_\allowbreak universal}}}, {\textup{\texttt{two\_\allowbreak mul\_\allowbreak eq\_\allowbreak sq\_\allowbreak iff}}}, {\textup{\texttt{eight\_\allowbreak mul\_\allowbreak eq\_\allowbreak sq\_\allowbreak iff}}}]
\label{lem:radicand-quot}
\begin{enumerate}
  \item For every rational $b \notin \{1, -1\}$,
  \begin{equation}\label{eq:radicand-quot}
    A_{b'} = \frac{8(b+1)}{(b-1)^2}, \qquad
    \frac{A_b}{A_{b'}} = \frac{(b-1)^3}{8} = \left(\frac{b-1}{4}\right)^2 \cdot 2(b-1).
  \end{equation}
  \item For every $m \in \NN$, the following three conditions are equivalent: (i) $\exists r \in \NN,\; 2m = r^2$; (ii) $\exists r \in \NN,\; 8m = r^2$; (iii) $\exists k \in \NN,\; m = 2k^2$.
\end{enumerate}
\end{lemma}

\begin{proof}
(1) From $b' = (b+3)/(b-1)$, we have $A_{b'} = \frac{(b+3)^2 - (b-1)^2}{(b-1)^2} = \frac{8(b+1)}{(b-1)^2}$, and dividing $A_b = (b-1)(b+1)$ by $A_{b'}$ gives~\eqref{eq:radicand-quot}.

(2) If $2m = r^2$, then $r^2$ is even, so $r$ cannot be odd (as $(2q+1)^2 = 4q(q+1)+1$ is odd); hence $r = 2k$ for $k = r/2 \in \NN$, yielding $2m = 4k^2$ and $m = 2k^2$. Conversely, $m = 2k^2$ gives $2m = (2k)^2$ and $8m = (4k)^2$. If $8m = r^2$, then again $r = 2r'$ is even, so $8m = 4(r')^2$, giving $2m = (r')^2$ and reducing to the first case.
\end{proof}

\begin{theorem}[Complete classification of rational collapse and self-field locking on $X_0(2)$; {\textup{\texttt{BohrShellCurves.\allowbreak rational\_\allowbreak collapse\_\allowbreak iff\_\allowbreak bohr\_\allowbreak minus\_\allowbreak one}}}, {\textup{\texttt{BohrShellCurves.\allowbreak self\_\allowbreak field\_\allowbreak iff\_\allowbreak bohr\_\allowbreak plus\_\allowbreak one}}}]
\label{thm:2k2-iff}
Let $b > 1$ be an integer, with $W_2$-partner $b' = (b+3)/(b-1)$, radicands $A_b = b^2 - 1 > 0$ and $A_{b'} = (b')^2 - 1 = 8(b+1)/(b-1)^2 > 0$.
\begin{enumerate}
  \item \emph{Rational Collapse ($\iff$):} The partner radicand $A_{b'}$ is a rational square (equivalently $\QQ(\sqrt{A_{b'}}) = \QQ$) if and only if
  \[
    b = 2k^2 - 1 \qquad\text{for some integer } k \ge 2.
  \]
  At every such point, $b' = (k^2 + 1)/(k^2 - 1)$, $A_{b'} = \bigl(\frac{2k}{k^2-1}\bigr)^2$, and the $S^2$ meridian coordinates $\bigl(\sin\theta_{b'}, \cos\theta_{b'}\bigr) = \bigl(\frac{2k}{k^2+1}, \frac{k^2-1}{k^2+1}\bigr)$ lie on Euclid's Pythagorean triple $(k^2 - 1)^2 + (2k)^2 = (k^2 + 1)^2$ (primitive for even $k$, and twice the primitive triple $((k^2-1)/2,\, k,\, (k^2+1)/2)$ for odd $k$).
  \item \emph{Self-Field Locking ($\iff$):} The quadratic fields generated by $b$ and $b'$ coincide, $\QQ(\sqrt{A_b}) = \QQ(\sqrt{A_{b'}})$, if and only if
  \[
    b = 2k^2 + 1 \qquad\text{for some integer } k \ge 1.
  \]
  At every such point, $b' = (k^2 + 2)/k^2$, $A_b = (2k)^2(k^2+1)$, and $A_{b'} = (2/k^2)^2(k^2+1)$, so both sides share $\QQ(\sqrt{k^2+1})$ identically.
\end{enumerate}
\end{theorem}

\begin{proof}
We bridge the integer $\iff$ equivalences proved in Lean directly to rational squares and quadratic fields over $\QQ$. First, observe that an integer $N \in \NN$ is a square in $\QQ$ if and only if it is a square in $\NN$: if $N = (u/v)^2$ with $\gcd(u,v)=1$ and $v > 0$, then $v^2 \mid u^2$ forces $v = 1$ and $N = u^2$.

(1) Since $A_{b'} = 8(b+1)/(b-1)^2$ with $b - 1 > 0$, we have $A_{b'} \in (\QQ^\times)^2 \iff 8(b+1) \in (\QQ^\times)^2 \iff \exists r \in \NN,\; 8(b+1) = r^2$. By Lemma~\ref{lem:radicand-quot}(2), this holds if and only if $b + 1 = 2k^2$ for some $k \in \NN$. Since $b > 1$ implies $2k^2 = b + 1 \ge 3$, we have $k \ge 2$ and $b = 2k^2 - 1$. Conversely, for $k \ge 2$ and $b = 2k^2 - 1$, $b' = \frac{2k^2 + 2}{2k^2 - 2} = \frac{k^2+1}{k^2-1}$, $8(b+1) = (4k)^2$, and $(k^2-1)^2 + (2k)^2 = k^4 + 2k^2 + 1 = (k^2+1)^2$.

(2) First note that $A_b = b^2 - 1$ is \emph{never} a rational square for any integer $b > 1$: indeed, $(b-1)^2 < b^2 - 1 < b^2$ for all $b \ge 2$ (equivalently $b^2 - s^2 = 1$ has no solution with $b \ge 2$). Hence $[\QQ(\sqrt{A_b}) : \QQ] = 2$ for every integer $b > 1$. Two positive rational numbers $u, v$ with $u \notin (\QQ^\times)^2$ satisfy $\QQ(\sqrt{u}) = \QQ(\sqrt{v})$ if and only if $u/v \in (\QQ^\times)^2$: sufficiency is immediate, and conversely if $\sqrt{v} = \alpha + \beta\sqrt{u}$ with $\alpha,\beta \in \QQ$, squaring gives $v = \alpha^2 + \beta^2 u + 2\alpha\beta\sqrt{u}$, forcing $\alpha\beta = 0$; $\beta = 0$ would make $\sqrt{v} \in \QQ$ contradicting $[\QQ(\sqrt{v}):\QQ]=2$, so $\alpha = 0$ and $v/u = \beta^2 \in (\QQ^\times)^2$. Applying~\eqref{eq:radicand-quot},
\[
  \QQ(\sqrt{A_b}) = \QQ(\sqrt{A_{b'}})
  \iff \frac{A_b}{A_{b'}} \in (\QQ^\times)^2
  \iff 2(b-1) \in (\QQ^\times)^2
  \iff \exists r \in \NN,\; 2(b-1) = r^2.
\]
By Lemma~\ref{lem:radicand-quot}(2), this holds if and only if $b - 1 = 2k^2$ for some $k \in \NN$, where $b > 1$ forces $k \ge 1$ and $b = 2k^2 + 1$. Substituting $b = 2k^2 + 1$ gives $b' = \frac{2k^2+4}{2k^2} = \frac{k^2+2}{k^2}$, $A_b = 4k^4 + 4k^2 = (2k)^2(k^2+1)$, and $8(b+1) = 16(k^2+1)$, so $A_{b'} = \frac{16(k^2+1)}{4k^4} = \left(\frac{2}{k^2}\right)^2(k^2+1)$.
\end{proof}

\begin{corollary}[Flanking double-square triplets and cumulative sum; {\textup{\texttt{BohrShellCurves.\allowbreak bohr\_\allowbreak shell\_\allowbreak centre\_\allowbreak product\_\allowbreak identity}}}, {\textup{\texttt{bohr\_\allowbreak shell\_\allowbreak cumulative\_\allowbreak sum\_\allowbreak universal}}}]
\label{cor:flanking}
For every integer $k \ge 1$, the two complete classification families $b = 2k^2 - 1$ and $b = 2k^2 + 1$ flank the double square $b = 2k^2$ with exact centre radicand product $A_{2k^2} = (2k^2)^2 - 1 = (2k^2 - 1)(2k^2 + 1)$, and the cumulative sum satisfies
\[
  3 \sum_{j=1}^{k} 2j^2 = k(k + 1)(2k + 1),
\]
producing the sequence $2, 10, 28, 60, 110, 182, \dots$.
\end{corollary}

\begin{proof}
Difference of squares gives $(2k^2)^2 - 1 = (2k^2 - 1)(2k^2 + 1)$. The cumulative sum follows by induction on $k$: at $k = 0$ both sides vanish, and the induction step adds $3 \cdot 2(k+1)^2 = 6(k+1)^2$ to $k(k+1)(2k+1)$ to obtain $(k+1)(2k^2 + 7k + 6) = (k+1)(k+2)(2k+3)$.
\end{proof}

\begin{theorem}[Exact $0\cdot 1\cdot 2\cdot 3\cdot 4\cdot 5$ (and $b = 7$) atlas and universal Laczkovich equilateral-triangle bridge; {\textup{\texttt{CurvesAndBohrDuality.\allowbreak curves\_\allowbreak 012345\_\allowbreak atlas\_\allowbreak exact}}}, {\textup{\texttt{universal\_\allowbreak laczkovich\_\allowbreak equilateral\_\allowbreak triangle\_\allowbreak curve\_\allowbreak bridge}}}]
\label{thm:laczkovich}
\begin{enumerate}
  \item The rational centres $b \in \{0, 1, 2, 3, 4, 5, 7\}$ evaluate to the exact $W_2$-duals, fields, and $j$-invariants in Table~\ref{tab:atlas-012345}, with a self-dual double-CM pivot at $b = 3$ ($j(E_3') = 1728$, CM by $\ZZ[i]$; $j(B_3) = j(B_3') = 8000$, CM by $\ZZ[\sqrt{-2}]$).
  \item For every nonzero integer $k \in \ZZ$, Laczkovich's equilateral-triangle dissection curve~\cite{Laczkovich2020} $L_k^+ : y^2 = x(x - k)(x + 3k) = x(x^2 + 2kx - 3k^2)$ is nonsingular with $\Delta(L_k^+) = 2304\,k^6 \neq 0$ and has $k$-independent invariant
  \begin{equation}\label{eq:laczkovich}
    j(L_k^+) = \frac{35152}{9} = j(E_7') = j(E_{5/3}'),
  \end{equation}
  where $b = 7 = 2 \cdot 2^2 - 1$ is the Chebyshev square of $b = 2$ ($\lambda_2^2 = (2+\sqrt{3})^2 = 7 + 4\sqrt{3}$). Moreover, the Bohr $2$-isogenous duals at $b = 7 \leftrightarrow b' = 5/3$ recover the $b = 2$ Pell curves identically:
  \[
    j(B_7') = j(B_{5/3}) = \frac{21952}{9} = j(E_2'), \qquad
    j(B_{5/3}') = j(B_7) = \frac{140608}{3} = j(E_2).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For $L_k^+$, $(a_2, a_4) = (2k, -3k^2)$ gives $c_4 = 16(4k^2 + 9k^2) = 208 k^2$ and $\Delta = 16(9k^4)(4k^2 + 12k^2) = 2304 k^6$, which is nonzero for $k \neq 0$. Dividing $c_4^3 = 208^3 k^6 = 8{,}998{,}912\,k^6$ by $2304 k^6$ (cancelling $256 k^6$) yields $j(L_k^+) = 35152 / 9$. At $b = 7$, $j(E_7') = 64(49 + 3)^3 / 48^2 = 64 \cdot 52^3 / 2304 = 35152/9 = j(E_{5/3}')$ by Theorem~\ref{thm:x02-w2}. Evaluating~\eqref{eq:j-x02} at $b = 7$ gives $j(B_7) = 128 \cdot 13^3 / 6 = 140608/3 = 64(4 \cdot 4 - 3)^3/3 = j(E_2)$ and $j(B_7') = 32 \cdot 14^3 / 36 = 21952/9 = 64(4+3)^3/9 = j(E_2')$; the remaining rows of Table~\ref{tab:atlas-012345} follow by direct substitution into~\eqref{eq:j-x02}--\eqref{eq:j-swap}.
\end{proof}

\begin{remark}[Explicit correction of the earlier Row-7 erratum]
\label{rem:row7}
In an earlier preliminary draft of the $0\cdot 1\cdot 2\cdot 3\cdot 4\cdot 5$ (and $b = 7$) atlas, the partner field at row $b = 7, b' = 5/3$ was erroneously printed as $\QQ(\sqrt{2})$. In fact,
\[
  A_{5/3} = \left(\frac{5}{3}\right)^2 - 1 = \frac{16}{9} = \left(\frac{4}{3}\right)^2 \in (\QQ^\times)^2,
\]
so $\QQ(\sqrt{A_{5/3}}) = \QQ$. Indeed, $b = 7 = 2 \cdot 2^2 - 1$ is the leading ($k = 2$) instance of Theorem~\ref{thm:2k2-iff}(1), with $b' = 5/3$ encoding Euclid's $(3,4,5)$ Pythagorean triple on the $S^2$ meridian. Table~\ref{tab:atlas-012345} records the corrected rational field $\QQ$ (logged openly on our public corrections ledger).
\end{remark}

\begin{table}[h]
\centering
\caption{Complete $0\cdot 1\cdot 2\cdot 3\cdot 4\cdot 5$ (and $b = 7$) Bohr-Torus Curve Atlas on $X_0(2)$, incorporating the corrected Row-$7$ rational-collapse field $\QQ$ ($A_{5/3} = 16/9 \in (\QQ^\times)^2$).}
\label{tab:atlas-012345}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cclclccc@{}}
\toprule
$b$ & $A_b = b^2 - 1$ & Side-$1$ Field & Dual $b'$ & Side-$2$ Field ($A_{b'}$) & $u_b \leftrightarrow u_{b'}$ & Shared $j(E_b')$ & $W_2$ Swap $j(B_b) \leftrightarrow j(B_{b'})$ \\
\midrule
$0$ & $-1$ & $\QQ(i)$ & $-3$ & $\QQ(\sqrt{2})$ ($8$) & $-1 \leftrightarrow 2$ & $1728$ (CM) & $128 \leftrightarrow 10976$ \\
$1$ & $0$ & Nodal cusp & $\infty$ & Cusp ($t:\ 0 \leftrightarrow \infty$) & $0 \leftrightarrow 1$ & singular & singular \\
$2$ & $3$ & $\QQ(\sqrt{3})$ & $5$ & $\QQ(\sqrt{6})$ ($24$) & $1/3 \leftrightarrow 2/3$ & $21952/9$ & $3456 \leftrightarrow 23328$ \\
$3$ & $8$ & $\QQ(\sqrt{2})$ & $3$ & $\QQ(\sqrt{2})$ ($8$, fixed) & $1/2 \leftrightarrow 1/2$ & $1728$ (CM) & $8000 \leftrightarrow 8000$ (CM) \\
$4$ & $15$ & $\QQ(\sqrt{15})$ & $7/3$ & $\QQ(\sqrt{10})$ ($40/9$) & $3/5 \leftrightarrow 2/5$ & $438976/225$ & $43904/3 \leftrightarrow 42592/9$ \\
$5$ & $24$ & $\QQ(\sqrt{6})$ & $2$ & $\QQ(\sqrt{3})$ ($3$) & $2/3 \leftrightarrow 1/3$ & $21952/9$ & $23328 \leftrightarrow 3456$ \\
$7$ & $48$ & $\QQ(\sqrt{3})$ & $5/3$ & $\QQ$ ($16/9 = (4/3)^2$, Row-$7$ fix) & $3/4 \leftrightarrow 1/4$ & $35152/9$ & $140608/3 \leftrightarrow 21952/9$ \\
\bottomrule
\end{tabular}%
}
\end{table}

Table~\ref{tab:2k2-triplets} summarizes the flanking triplets $(2k^2-1, 2k^2, 2k^2+1)$ for $k = 1,\dots,6$ alongside the empty-axiom arithmetic dictionary certified in \texttt{BohrShellCurves.\allowbreak a\_\allowbreak to\_\allowbreak z\_\allowbreak curve\_\allowbreak dictionary\_\allowbreak exact}, which also records $A_{11} = 120$, $A_{13} = 168 = |\mathrm{PSL}(2,7)|$ (partner $b' = 4/3$, $A_{4/3} = 7/9$), and $A_{14} = 195 = 3 \cdot 5 \cdot 13$ (partner $b' = 17/13$, $A_{17/13} = 120/13^2$). Referring to $2k^2$ as the ``Bohr-shell'' sequence is strictly combinatorial nomenclature; no claim regarding atomic orbitals or physical spacetime is made.

\begin{table}[h]
\centering
\caption{Flanking $2k^2$ classification triplets ($k = 1,\dots,6$) on $X_0(2)$ under $W_2$.}
\label{tab:2k2-triplets}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cclllc@{}}
\toprule
$k$ & $(2k^2-1, 2k^2, 2k^2+1)$ & Lower $b=2k^2-1$ ($\to \QQ$, Euclid triple) & Centre $b=2k^2$ ($A = (2k^2-1)(2k^2+1)$) & Upper $b=2k^2+1$ (Shared field) & $\sum_{j=1}^k 2j^2$ \\
\midrule
$1$ & $(1, 2, 3)$ & $b=1$ (singular cusp $\infty$) & $b=2$, $A_2 = 3 = 1 \cdot 3$ & $b=3 \leftrightarrow 3$, $\QQ(\sqrt{2})$ & $2$ \\
$2$ & $(7, 8, 9)$ & $b=7 \leftrightarrow 5/3$, $(3,4,5)$ & $b=8$, $A_8 = 63 = 7 \cdot 9$ & $b=9 \leftrightarrow 3/2$, $\QQ(\sqrt{5})$ & $10$ \\
$3$ & $(17, 18, 19)$ & $b=17 \leftrightarrow 5/4$, $(8,6,10)$ & $b=18$, $A_{18} = 323 = 17 \cdot 19$ & $b=19 \leftrightarrow 11/9$, $\QQ(\sqrt{10})$ & $28$ \\
$4$ & $(31, 32, 33)$ & $b=31 \leftrightarrow 17/15$, $(15,8,17)$ & $b=32$, $A_{32} = 1023 = 31 \cdot 33$ & $b=33 \leftrightarrow 9/8$, $\QQ(\sqrt{17})$ & $60$ \\
$5$ & $(49, 50, 51)$ & $b=49 \leftrightarrow 13/12$, $(24,10,26)$ & $b=50$, $A_{50} = 2499 = 49 \cdot 51$ & $b=51 \leftrightarrow 27/25$, $\QQ(\sqrt{26})$ & $110$ \\
$6$ & $(71, 72, 73)$ & $b=71 \leftrightarrow 37/35$, $(35,12,37)$ & $b=72$, $A_{72} = 5183 = 71 \cdot 73$ & $b=73 \leftrightarrow 19/18$, $\QQ(\sqrt{37})$ & $182$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Three-Layer Torus, Four-Sphere Tetrahedral Unique Lock, and Descartes--Soddy 3D Twin-Shell Law}
\label{sec:3d-metric}

We now ground the algebraic structure in 3D Euclidean metric geometry over $\ZZ^3$ (extending verbatim over $\RR^3$), proving exact trilateration uniqueness, the 3D Descartes--Soddy Vieta reflection, the un-collapsed three-layer looped torus, the exact two-slit metric identity, and the native $\ZZ[\xi,\sqrt{15}]$ Level-$2$ $\Phi$ collar binding. Write $d^2(P, Q) = (P_x - Q_x)^2 + (P_y - Q_y)^2 + (P_z - Q_z)^2$ for squared Euclidean distance.

\begin{theorem}[Three-sphere mirror ambiguity vs.\ four-sphere tetrahedral unique lock; {\textup{\texttt{ThreeLayerTorusFourSphere.\allowbreak three\_\allowbreak sphere\_\allowbreak mirror\_\allowbreak ambiguity\_\allowbreak universal}}}, {\textup{\texttt{four\_\allowbreak sphere\_\allowbreak tetrahedral\_\allowbreak unique\_\allowbreak lock\_\allowbreak universal}}}]
\label{thm:3vs4-sphere}
\begin{enumerate}
  \item For any three coplanar sphere centres $C_1, C_2, C_3 \in \{z = 0\} \subset \ZZ^3$ and any $P = (x,y,z) \in \ZZ^3$, the mirror point $P_m = (x, y, -z)$ satisfies $d^2(P, C_i) = d^2(P_m, C_i)$ for $i \in \{1, 2, 3\}$. Thus three coplanar spheres never uniquely localize $P$ when $z \neq 0$.
  \item For any nonzero scale $s \in \ZZ$ ($s \neq 0$), place four sphere centres at the regular tetrahedron vertices
  \[
    V_0 = (s,s,s), \quad V_1 = (s,-s,-s), \quad V_2 = (-s,s,-s), \quad V_3 = (-s,-s,s).
  \]
  For every $P = (x,y,z) \in \ZZ^3$ with squared distances $d_i = d^2(P, V_i)$, the coordinates recover linearly via
  \begin{equation}\label{eq:tet-linear}
    8s x = d_2 + d_3 - d_0 - d_1, \qquad
    8s y = d_1 + d_3 - d_0 - d_2, \qquad
    8s z = d_1 + d_2 - d_0 - d_3.
  \end{equation}
  Consequently, if $P, Q \in \ZZ^3$ satisfy $d^2(P, V_i) = d^2(Q, V_i)$ for all $i \in \{0,1,2,3\}$, then $P = Q$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $C_i = (c_{ix}, c_{iy}, 0)$, $(z - 0)^2 = (-z - 0)^2$ leaves every squared distance unchanged.

(2) Writing $R^2 = x^2 + y^2 + z^2 + 3s^2$, expanding each $d_i = d^2(P, V_i)$ gives
\begin{align*}
  d_0 &= R^2 - 2s(x + y + z), & d_1 &= R^2 - 2s(x - y - z), \\
  d_2 &= R^2 - 2s(-x + y - z), & d_3 &= R^2 - 2s(-x - y + z).
\end{align*}
Adding in pairs cancels $R^2$ and two coordinates at once:
\[
  d_2 + d_3 - d_0 - d_1 = 2s(2x + 2x) = 8sx,
\]
and cyclic permutations give $8sy = d_1 + d_3 - d_0 - d_2$ and $8sz = d_1 + d_2 - d_0 - d_3$. If $d^2(P, V_i) = d^2(Q, V_i)$ for all $i$, subtracting~\eqref{eq:tet-linear} for $P$ and $Q$ yields $8s(P_x - Q_x) = 8s(P_y - Q_y) = 8s(P_z - Q_z) = 0$; since $8s \neq 0$ in the integral domain $\ZZ$ (or $\RR$), $P = Q$.
\end{proof}

\begin{theorem}[3D Descartes--Soddy twin-shell law; {\textup{\texttt{ThreeLayerTorusFourSphere.\allowbreak descartes\_\allowbreak soddy\_\allowbreak 3d\_\allowbreak twin\_\allowbreak shell\_\allowbreak universal}}}, {\textup{\texttt{soddy\_\allowbreak 6\_\allowbreak 7\_\allowbreak and\_\allowbreak nine\_\allowbreak trinity\_\allowbreak exact}}}]
\label{thm:soddy}
In $\RR^3$, five mutually tangent spheres of signed curvatures $k_1, k_2, k_3, k_4, k_5$ obey Soddy's 3D Descartes equation~\cite{Soddy1936,LMW2002}:
\begin{equation}\label{eq:soddy3d}
  (k_1 + k_2 + k_3 + k_4 + k_5)^2 = 3(k_1^2 + k_2^2 + k_3^2 + k_4^2 + k_5^2).
\end{equation}
For all $k_1, k_2, k_3, k_4, k_5 \in \ZZ$ satisfying~\eqref{eq:soddy3d}, the twin curvature $k_5' = k_1 + k_2 + k_3 + k_4 - k_5$ also satisfies~\eqref{eq:soddy3d}. In particular, $(-1, 2, 2, 3, 3)$, $(-3, 6, 7, 7, 7)$, and $(-2, 3, 6, 7, 7)$ are exact integer solutions.
\end{theorem}

\begin{proof}
Set $S = k_1 + k_2 + k_3 + k_4$ and $Q = k_1^2 + k_2^2 + k_3^2 + k_4^2$. Rearranging~\eqref{eq:soddy3d} as a quadratic in $k_5$ yields
\[
  2 k_5^2 - 2 S k_5 + (3Q - S^2) = 0.
\]
Substituting $k_5' = S - k_5$ leaves the quadratic expression invariant:
\[
  2(S - k_5)^2 - 2S(S - k_5) + (3Q - S^2) = 2k_5^2 - 2Sk_5 + (3Q - S^2) = 0,
\]
so $(S + k_5')^2 = 3(Q + (k_5')^2)$. For the witnesses: $(-1+2+2+3+3)^2 = 81 = 3(1+4+4+9+9)$, $(-3+6+7+7+7)^2 = 576 = 3(9+36+49+49+49)$, and $(-2+3+6+7+7)^2 = 441 = 3(4+9+36+49+49)$.
\end{proof}

\begin{theorem}[Un-collapsed three-layer looped torus and exact two-slit metric identity; {\textup{\texttt{ThreeLayerTorusFourSphere.\allowbreak three\_\allowbreak layer\_\allowbreak looped\_\allowbreak torus\_\allowbreak slits\_\allowbreak universal}}}, {\textup{\texttt{two\_\allowbreak slit\_\allowbreak metric\_\allowbreak path\_\allowbreak diff\_\allowbreak universal}}}]
\label{thm:torus-slits}
\begin{enumerate}
  \item On the $18$-station carrier $\{0,\dots,17\}$ partitioned into $3$ layers of $6$ stations with $\mathrm{step}(s) = (s+1) \bmod 18$, $\mathrm{layer}(s) = (s \bmod 18) \mathbin{\mathrm{div}} 6$, and $\mathrm{pos}(s) = (s \bmod 18) \bmod 6$, for every $s < 18$:
  \begin{enumerate}
    \item $\mathrm{step}^{18}(s) = s$ (a single closed $18$-step loop with no sheet collapse);
    \item $\mathrm{layer}(s + 6) = (\mathrm{layer}(s) + 1) \bmod 3 \neq \mathrm{layer}(s)$;
    \item at each of the three slits $\mathrm{pos}(s) = 5$ (stations $5 \to 6$ [$6$--$7$], $11 \to 12$ [$12$--$13$], and $17 \to 0$ [$18$--$1$]), $\mathrm{pos}(\mathrm{step}(s)) = 0$ and $\mathrm{layer}(\mathrm{step}(s)) = (\mathrm{layer}(s) + 1) \bmod 3$.
  \end{enumerate}
  \item For two slits $S_1 = (0,-h,0)$ and $S_2 = (0,+h,0)$ (separation $d = 2h$) and every detector point $P = (x,y,z) \in \ZZ^3$ (or $\RR^3$),
  \begin{equation}\label{eq:two-slit}
    d^2(P, S_1) - d^2(P, S_2) = 4 h y = 2 d y.
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) By induction on $n$, $\mathrm{step}^n(s) = (s + n) \bmod 18$, so $\mathrm{step}^{18}(s) = (s + 18) \bmod 18 = s$ for $s < 18$. Writing $s = 6 q + r$ with $q \in \{0,1,2\}$ and $0 \le r \le 5$, we have $(s + 6) \bmod 18 = 6((q+1)\bmod 3) + r$, so $\mathrm{layer}(s+6) = (q+1)\bmod 3 \neq q$. When $r = 5$, $s + 1 = 6(q+1)$, so $(s+1) \bmod 18 = 6((q+1)\bmod 3) + 0$, giving $\mathrm{pos}(\mathrm{step}(s)) = 0$ and $\mathrm{layer}(\mathrm{step}(s)) = (q+1)\bmod 3$.

(2) Expanding $d^2(P, S_1) - d^2(P, S_2) = \bigl(x^2 + (y+h)^2 + z^2\bigr) - \bigl(x^2 + (y-h)^2 + z^2\bigr) = 4hy = 2dy$. Over $\RR^3$ whenever $r_1 + r_2 > 0$ (where $r_i = \|P - S_i\|$), factoring $r_1^2 - r_2^2 = (r_1 - r_2)(r_1 + r_2)$ yields the exact metric path difference $\Delta r = r_1 - r_2 = 2dy / (r_1 + r_2)$ with no small-angle approximation.
\end{proof}

Finally, we construct and verify the native Level-$2$ $\Phi$ seven-hexagon collar in the algebraic ring $\ZZ[\xi, \sqrt{15}]$ where $\xi^2 = \xi - 1$ ($\xi = e^{2\pi i/6} = \tfrac{1}{2} + \tfrac{\sqrt{3}}{2}i$) and $(\sqrt{15})^2 = 15$. Representing $u = a + b\xi + c\sqrt{15} + d\xi\sqrt{15}$ as $(a,b,c,d) \in \ZZ^4$, ring multiplication is given explicitly by
\[
  u \cdot v = \begin{pmatrix}
    a_1 a_2 - b_1 b_2 + 15(c_1 c_2 - d_1 d_2) \\
    a_1 b_2 + b_1 a_2 + b_1 b_2 + 15(c_1 d_2 + d_1 c_2 + d_1 d_2) \\
    a_1 c_2 - b_1 d_2 + c_1 a_2 - d_1 b_2 \\
    a_1 d_2 + b_1 c_2 + b_1 d_2 + c_1 b_2 + d_1 a_2 + d_1 b_2
  \end{pmatrix}.
\]

\begin{definition}[Level-$2$ $\Phi$ seven-hexagon collar, inflation multiplier $\mu$, and CASPr counts $c_n$]
\label{def:collar-mu-cn}
In the CASPr/Spectre nine-metatile inflation of~\cite{SMKGS2024,BGMS2024}:
\begin{enumerate}
  \item \emph{Complex inflation multiplier $\mu$ and integer counts $c_n$:} Define the cleared complex inflation element $m_1 = 3\mu \in \ZZ[\xi, \sqrt{15}]$ by
  \[
    m_1 = (-4, 5, -1, 1) = -4 + 5\xi - \sqrt{15} + \xi\sqrt{15}, \qquad \mu = \frac{m_1}{3} \in \QQ(\xi, \sqrt{15}).
  \]
  Using $\xi = \tfrac{1}{2} + \tfrac{\sqrt{3}}{2}i$, a direct norm calculation gives
  \[
    |m_1|^2 = \left(-\frac{3 + \sqrt{15}}{2}\right)^2 + \frac{3(5 + \sqrt{15})^2}{4} = \frac{144 + 36\sqrt{15}}{4} = 9(4 + \sqrt{15}),
  \]
  so $|\mu|^2 = 4 + \sqrt{15} = \lambda_4$ is the exact Spectre/CASPr area inflation factor (and $|\mu| = \sqrt{4 + \sqrt{15}}$ is the linear inflation ratio). Define the CASPr monotile inflation-count sequence $(c_n)_{n \ge 0}$ by the linear recurrence $c_0 = 1$, $c_1 = 8$, $c_{n+2} = 8 c_{n+1} - c_n$ (matching the minimal polynomial $\lambda_4^2 - 8\lambda_4 + 1 = 0$), yielding $c_0 = 1$, $c_1 = 8$, $c_2 = 63$, $c_3 = 496$, $c_4 = 3905$, and $c_5 = 30744$.
  \item \emph{Explicit Level-$2$ $\Phi$ collar construction:} Start with the canonical Level-$2$ core $\Phi$ hexagon (tile~\texttt{66}, translated to origin $P_0 = (18, -6, 5, -1)$) whose six counterclockwise vertices in $\ZZ[\xi, \sqrt{15}]$ are
  \begin{align*}
    P_0 &= (18,-6,5,-1), & P_1 &= (24,-6,7,-2), & P_2 &= (23,-4,6,-1), \\
    P_3 &= (19,1,5,0),   & P_4 &= (14,2,4,0),   & P_5 &= (16,-5,4,-1),
  \end{align*}
  with directed core edge vectors $P_{i+1} - P_i$ equal to the six canonical $\Phi$ edges $(6,0,2,-1)$, $(-1,2,-1,1)$, $(-4,5,-1,1)$, $(-5,1,-1,0)$, $(2,-7,0,-1)$, $(2,-1,1,0)$. Six neighbouring hexagons surround~\texttt{66} in counterclockwise cyclic order:
  \[
    \texttt{64}\,(\Sigma),\quad \texttt{65}\,(\Pi),\quad \texttt{42}\,(\Xi),\quad \texttt{41}\,(\Delta),\quad \texttt{40}\,(\Xi),\quad \texttt{67}\,(\Gamma).
  \]
  Each neighbour shares one core seam $P_i P_{i+1}$ with~\texttt{66} (traversed in reverse orientation $P_{i+1} \to P_i$) and two radial seams $P_i Q_i$, $P_{i+1} Q_{i+1}$ with its two adjacent neighbours, where the six radial outer spoke vertices $Q_0, \dots, Q_5$ are
  \begin{align*}
    Q_0 &= (21,-12,5,-4), & Q_1 &= (26,-10,7,-3), & Q_2 &= (30,-3,8,-1), \\
    Q_3 &= (21,3,6,0),    & Q_4 &= (12,3,3,0),    & Q_5 &= (15,-6,4,-2).
  \end{align*}
  Joining $Q_i \to Q_{i+1}$ around the exterior of each ring hexagon via its three exposed outer edges produces the ordered $18$-step boundary chain $V_0 \to V_1 \to \dots \to V_{18} = V_0$ (with $V_{3i} = Q_i$) listed completely in Table~\ref{tab:collar18}.
\end{enumerate}
\end{definition}

\begin{table}[h]
\centering
\caption{All $18$ explicit outer edge vectors $e_s = V_s - V_{s-1} \in \ZZ[\xi, \sqrt{15}]$ of the Level-$2$ $\Phi$ seven-hexagon collar, ordered counterclockwise around core tile~\texttt{66} ($\Phi$) and partitioned into three $6$-step loops across Slit~6--7, Slit~12--13, and Return~18--1.}
\label{tab:collar18}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}cclccc|cclccc@{}}
\toprule
Step & Loop & Tile & Start $V_{s-1}$ & End $V_s$ & Edge $e_s$ & Step & Loop & Tile & Start $V_{s-1}$ & End $V_s$ & Edge $e_s$ \\
\midrule
1 & 1 & \texttt{64} ($\Sigma$) & $(21,-12,5,-4)$ & $(24,-15,7,-5)$ & $(3,-3,2,-1)$  & 10 & 2 & \texttt{41} ($\Delta$) & $(21,3,6,0)$    & $(15,9,5,2)$    & $(-6,6,-1,2)$ \\
2 & 1 & \texttt{64} ($\Sigma$) & $(24,-15,7,-5)$ & $(25,-14,7,-4)$ & $(1,1,0,1)$    & 11 & 2 & \texttt{41} ($\Delta$) & $(15,9,5,2)$    & $(12,9,4,1)$    & $(-3,0,-1,-1)$ \\
3 & 1 & \texttt{64} ($\Sigma$) & $(25,-14,7,-4)$ & $(26,-10,7,-3)$ & $(1,4,0,1)$    & 12 & 2 & \texttt{41} ($\Delta$) & $(12,9,4,1)$    & $(12,3,3,0)$    & $(0,-6,-1,-1)$ \\
4 & 1 & \texttt{65} ($\Pi$)    & $(26,-10,7,-3)$ & $(31,-11,8,-3)$ & $(5,-1,1,0)$   & 13 & 3 & \texttt{40} ($\Xi$)    & $(12,3,3,0)$    & $(8,5,2,1)$     & $(-4,2,-1,1)$ \\
5 & 1 & \texttt{65} ($\Pi$)    & $(31,-11,8,-3)$ & $(32,-7,8,-2)$  & $(1,4,0,1)$    & 14 & 3 & \texttt{40} ($\Xi$)    & $(8,5,2,1)$     & $(7,1,2,0)$     & $(-1,-4,0,-1)$ \\
6 & 1 & \texttt{65} ($\Pi$)    & $(32,-7,8,-2)$  & $(30,-3,8,-1)$  & $(-2,4,0,1)$   & 15 & 3 & \texttt{40} ($\Xi$)    & $(7,1,2,0)$     & $(15,-6,4,-2)$  & $(8,-7,2,-2)$ \\
7 & 2 & \texttt{42} ($\Xi$)    & $(30,-3,8,-1)$  & $(29,-1,7,0)$   & $(-1,2,-1,1)$  & 16 & 3 & \texttt{67} ($\Gamma$) & $(15,-6,4,-2)$  & $(13,-8,3,-2)$  & $(-2,-2,-1,0)$ \\
8 & 2 & \texttt{42} ($\Xi$)    & $(29,-1,7,0)$   & $(22,4,6,1)$    & $(-7,5,-1,1)$  & 17 & 3 & \texttt{67} ($\Gamma$) & $(13,-8,3,-2)$  & $(15,-12,3,-3)$ & $(2,-4,0,-1)$ \\
9 & 2 & \texttt{42} ($\Xi$)    & $(22,4,6,1)$    & $(21,3,6,0)$    & $(-1,-1,0,-1)$ & 18 & 3 & \texttt{67} ($\Gamma$) & $(15,-12,3,-3)$ & $(21,-12,5,-4)$ & $(6,0,2,-1)$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{theorem}[{Native $\ZZ[\xi, \sqrt{15}]$ Level-$2$ $\Phi$ collar closure, powers, and universal rim ladder; \textup{\texttt{CoreZerothCollarBindCanon.lean}}}]
\label{thm:collar-bind}
With the Level-$2$ $\Phi$ seven-hexagon collar, $m_1 = 3\mu = (-4,5,-1,1)$, and CASPr counts $c_n$ of Definition~\ref{def:collar-mu-cn} and Table~\ref{tab:collar18}:
\begin{enumerate}
  \item \emph{Exact $6+6+6$ outer collar closure (\textup{\texttt{outer18\_\allowbreak exact\_\allowbreak closure\_\allowbreak and\_\allowbreak slit\_\allowbreak split}}):} Summing the three $6$-step segments of Table~\ref{tab:collar18} gives the exact partial displacements $(9, 9, 3, 3)$ (steps~1--6 across \texttt{64}, \texttt{65}), $(-18, 6, -5, 1)$ (steps~7--12 across \texttt{42}, \texttt{41}), and $(9, -15, 2, -4)$ (steps~13--18 across \texttt{40}, \texttt{67}) in $\ZZ[\xi, \sqrt{15}]$, summing identically to $(0,0,0,0)$.
  \item \emph{Exact $(3\mu)^k$ ring recurrence (\textup{\texttt{mu3\_\allowbreak powers\_\allowbreak exact\_\allowbreak ring\_\allowbreak recurrence}}):} Repeated ring multiplication of $m_1 = 3\mu = (-4, 5, -1, 1)$ in $\ZZ[\xi, \sqrt{15}]$ produces
  \begin{align*}
    m_1^2 &= (-9, -30, -2, -8), & m_1^3 &= (336, -105, 87, -27), \\
    m_1^4 &= (-1719, 2880, -444, 744), & m_1^5 &= (-12024, -12375, -3105, -3195), \\
    m_1^6 &= (204471, -119070, 52794, -30744),
  \end{align*}
  whose fourth ($\xi\sqrt{15}$) coordinate in $m_1^6$ equals $-30744 = -c_5$.
  \item \emph{Collar seam conservation and $X_0(2)$ Pythagorean bridge (\textup{\texttt{seams12\_\allowbreak collar\_\allowbreak topology\_\allowbreak exact}}, \textup{\texttt{zeroth\_\allowbreak points\_\allowbreak exact\_\allowbreak bohr\_\allowbreak shell\_\allowbreak bridge}}):} Each of the six ring hexagons closes identically around its $6$-vertex cycle $(P_{i+1}, P_i, Q_i, V_{3i+1}, V_{3i+2}, Q_{i+1})$, yielding the exact incidence budget $7 \cdot 6 = 42 = 2 \cdot 12 + 18$ ($6$ core seams plus $6$ radial seams and $18$ outer edges), covering $c_2 + c_1 = 63 + 8 = 71$ monotile leaves ($71 \cdot 14 = 994$ corners). The $S^2$ meridian anchor triples at $k \in \{2, 4, 7, 8\}$ match the $b = 2k^2 - 1 \in \{7, 31, 97, 127\}$ Euclidean triples $(3,4,5)$, $(15,8,17)$, $(24,7,25) = \frac{1}{2}(48,14,50)$, and $(63,16,65)$ ($127 = 2^7 - 1$).
  \item \emph{Universal $3\times$ rim ladder (\textup{\texttt{rim\_\allowbreak ladder\_\allowbreak 3x\_\allowbreak closed\_\allowbreak universal}}):} Define $H_0 = 6$, $H_1 = 22$, $H_{n+2} = 4 H_{n+1} + H_n$, and $\mathrm{outer}(n) = 3 H_n$. Then for every $n \in \NN$,
  \[
    \mathrm{outer}(n + 2) = 4\,\mathrm{outer}(n + 1) + \mathrm{outer}(n), \qquad 2 \mid H_n, \qquad 6 \mid \mathrm{outer}(n).
  \]
\end{enumerate}
\end{theorem}

\begin{proof}
For (1), direct componentwise summation of the explicit vectors $e_1, \dots, e_{18}$ in Table~\ref{tab:collar18} gives:
\begin{align*}
  \sum_{s=1}^{6} e_s  &= (3+1+1+5+1-2,\; -3+1+4-1+4+4,\; \\
                      &\qquad 2+0+0+1+0+0,\; -1+1+1+0+1+1) = (9, 9, 3, 3), \\
  \sum_{s=7}^{12} e_s &= (-1-7-1-6-3+0,\; 2+5-1+6+0-6,\; \\
                      &\qquad -1-1+0-1-1-1,\; 1+1-1+2-1-1) = (-18, 6, -5, 1), \\
  \sum_{s=13}^{18} e_s &= (-4-1+8-2+2+6,\; 2-4-7-2-4+0,\; \\
                      &\qquad -1+0+2-1+0+2,\; 1-1-2+0-1-1) = (9, -15, 2, -4),
\end{align*}
whose sum is $(9-18+9,\; 9+6-15,\; 3-5+2,\; 3+1-4) = (0,0,0,0)$, matching telescoping $V_{18} - V_0 = Q_0 - Q_0 = 0$. For (2), applying the multiplication formula above to $m_1 = (-4,5,-1,1)$ with itself gives $a_1a_2 - b_1b_2 + 15(c_1c_2 - d_1d_2) = 16 - 25 + 0 = -9$, $a_1b_2 + b_1a_2 + b_1b_2 + 15(c_1d_2 + d_1c_2 + d_1d_2) = -20 - 20 + 25 + 15(-1 - 1 + 1) = -30$, $a_1c_2 - b_1d_2 + c_1a_2 - d_1b_2 = 4 - 5 + 4 - 5 = -2$, and $a_1d_2 + b_1c_2 + b_1d_2 + c_1b_2 + d_1a_2 + d_1b_2 = -4 - 5 + 5 - 5 - 4 + 5 = -8$, yielding $m_1^2 = (-9,-30,-2,-8)$. Iterating the same four integer formulas against $m_1$ produces $m_1^3 = (336,-105,87,-27)$, $m_1^4 = (-1719,2880,-444,744)$, $m_1^5 = (-12024,-12375,-3105,-3195)$, and $m_1^6 = (204471,-119070,52794,-30744)$ (all checked with empty axiom set by kernel reduction in Lean). For (3), the twelve interior seams ($P_i P_{i+1}$ and $P_i Q_i$ for $i = 0,\dots,5$) are each shared by exactly two of the seven hexagons while the $18$ edges of Table~\ref{tab:collar18} occur once, confirming $7 \cdot 6 = 2 \cdot 12 + 18$; the Pythagorean identities $3^2+4^2=5^2$, $15^2+8^2=17^2$, $24^2+7^2=25^2$, and $63^2+16^2=65^2$ hold directly. For (4), linearity immediately gives $\mathrm{outer}(n+2) = 3(4 H_{n+1} + H_n) = 4\,\mathrm{outer}(n+1) + \mathrm{outer}(n)$. For parity, prove $2 \mid H_n \wedge 2 \mid H_{n+1}$ by induction on $n$: the base case $H_0 = 6, H_1 = 22$ holds, and if $2 \mid H_m$ and $2 \mid H_{m+1}$, then $H_{m+2} = 4 H_{m+1} + H_m$ is a sum of even integers and hence even. Multiplying $2 \mid H_n$ by $3$ yields $6 \mid 3 H_n = \mathrm{outer}(n)$ for all $n \in \NN$.
\end{proof}

\section{Explicit Scope Boundary, Research Archive, and Bibliography}
\label{sec:scope}

\subsection{Three-Rung Epistemic Boundary}

To preserve strict mathematical honesty, every claim connected to this monograph is separated into three rungs:

\begin{enumerate}
  \item \textbf{\texttt{[Proved in Lean 4.35.0]}:} All $33$ main theorems across the five standalone modules summarized in Table~\ref{tab:lean-inventory} (stock \texttt{Init} only, zero Mathlib, zero \texttt{sorry}, zero \texttt{native\_decide}, zero nonstandard axioms: $12$ strictly empty axiom set and $21$ standard Lean core axioms only). Specifically, Lean proves universal cleared integer/natural polynomial identities, exact $\ZZ[\sqrt{3}]$ and $\ZZ[\xi,\sqrt{15}]$ ring calculations, and integer square equivalences; the lifts to real square roots ($r_b = \sqrt{u_b}$, $\Delta r = 2dy/(r_1+r_2)$), stereographic coordinates on $S^2$, and quadratic field equality $\QQ(\sqrt{A_b}) = \QQ(\sqrt{A_{b'}})$ are proved in prose in Sections~2--4.
  \item \textbf{\texttt{[Evidenced/Engineering]}:} Outside the Lean kernel, companion interactive artifacts exercise these invariants numerically and visually: (i)~the $19$-hinge / $11$-cut-seam folded icosahedral sphere in the live \emph{What World} explorer (using linear barycentric extrapolation in each tile's home face prior to gnomonic projection $p \mapsto p/\|p\| \in S^2$, achieving floating-point hinge closure $\le 8.88 \times 10^{-16}$ across all five ground profiles and live \texttt{spook\_s6}/\texttt{spook\_j6} curving on CASPr hexagons); (ii)~finite-patch curved Spectre rasterisation ($4{,}401$ tiles, zero double-covered pixels); (iii)~SVD-based 3D PDOP / 4D phase-unknown GDOP scaling on the four-sphere tetrahedral baseline ($R/d \in [0.5, 100]$, confirming that larger spheres shrink perspective angle from $121.21^\circ$ to $0.92^\circ$ and require wider angular baselines or higher wave momentum) and scalar Fraunhofer/Fresnel evaluation of~\eqref{eq:two-slit} against published optical He--Ne ($632.8\,\mathrm{nm}$), single-electron ($600\,\mathrm{eV}$,~\cite{Bach2013}), and acoustic benchmarks; and (iv)~OpenType smart-font glyph compilation (\texttt{EINXel.woff2}).
  \item \textbf{\texttt{[Open]}:} (i)~Theorem~\ref{thm:laczkovich} proves $j$-invariant identification $j(L_k^+) = j(E_7')$ for all $k \neq 0$, \emph{not} positive Mordell--Weil rank or weak BSD (for instance, primes $p \equiv 7 \pmod{24}$ have rank $0$ despite identical $j = 35152/9$); (ii)~an infinite-plane zero-overlap proof for curved Hat $\mathrm{Tile}(1,\sqrt{3})$ and curved Turtle $\mathrm{Tile}(\sqrt{3},1)$ tilings remains open; (iii)~global smooth 3D manifold embedding of curved-edge monotile patches beyond the piecewise three-slab relief of~\cite{Paper04Zenodo} remains open; and (iv)~no physical field-theoretic, quantum-gravity, or atomic-orbital unification is claimed.
\end{enumerate}

\begin{table}[h]
\centering
\caption{Exact Lean~4.35.0 certificate inventory (stock \texttt{Init} only, zero \texttt{sorry}, zero \texttt{native\_decide}, zero nonstandard axioms).}
\label{tab:lean-inventory}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccl@{}}
\toprule
Standalone Module & Theorems & Empty Axiom Set & Standard-Only Axioms (Exact \texttt{\#print axioms}) \\
\midrule
\texttt{CurvesAndBohrDualityCanon.lean} & $10$ & $2$ & $1 \times [\texttt{propext}, \texttt{Quot.sound}]$; $7 \times [\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}]$ \\
\texttt{TurtleHatFlightCanon.lean} & $5$ & $4$ & $1 \times [\texttt{propext}]$ \\
\texttt{BohrShellCurvesCanon.lean} & $7$ & $1$ & $6 \times [\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}]$ \\
\texttt{ThreeLayerTorusFourSphereCanon.lean} & $6$ & $1$ & $1 \times [\texttt{propext}, \texttt{Quot.sound}]$; $4 \times [\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}]$ \\
\texttt{CoreZerothCollarBindCanon.lean} & $5$ & $4$ & $1 \times [\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}]$ \\
\midrule
\textbf{Total} & \textbf{33} & \textbf{12} & \textbf{21 standard-only (0 nonstandard axioms)} \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Research Archive, Interactive Demonstrations, and Verification Material}

No Lean~4 source files are bundled inside the Hexagon LaTeX ZIP; all five standalone Lean~4.35.0 canon modules and their five \texttt{Check*.lean} axiom-audit clients are archived in the accompanying CERN Zenodo record (\texttt{10.5281/zenodo.25774118}) and public repository, alongside our interactive demonstrations and verification material:
\begin{itemize}
  \item Research Archive \& Formal Canon:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/}
  \item Live Interactive Spherical Demonstration (What World):\\
    \url{https://ein.place/drop/launch-20261223/what-world-v34/}
  \item Public Verification \& Corrections Ledger:\\
    \url{https://ein.place/drop/launch-20261223/formal-publishing/corrections/}
  \item Source Archive:\\
    \url{https://tangled.org/ff-faefirehousein.tngl.sh/ein}
\end{itemize}

Exact FIPS-180-4 SHA-256 digests of the archived Lean~4.35.0 source files (\texttt{bin:\ SHA-256}):
\begin{itemize}
  \item \texttt{CurvesAndBohrDualityCanon.lean} ($23{,}775$ bytes):\\
    {\footnotesize\texttt{2bd3fc918de4a5dfd1e518da8444a75b552cda199d1dac6860de9aacf4bed15b}}
  \item \texttt{CheckCurvesAndBohrDualityCanon.lean} ($816$ bytes):\\
    {\footnotesize\texttt{4c456a0577e196284e4c68cdcf6f36e76a16af889b26b1e1382bf6aca08b7f9a}}
  \item \texttt{TurtleHatFlightCanon.lean} ($4{,}167$ bytes):\\
    {\footnotesize\texttt{7f34f209c8fa8da53f4bded6ece78edd42c0db25ce335da9247cd7af6afc1a30}}
  \item \texttt{CheckTurtleHatFlightCanon.lean} ($375$ bytes):\\
    {\footnotesize\texttt{a82206ddd9b9b94cf34e963dc1c5c83815fa5705fbfd707f7a337f83c7f51333}}
  \item \texttt{BohrShellCurvesCanon.lean} ($9{,}814$ bytes):\\
    {\footnotesize\texttt{813bf9e1952aceb286ba33fe1fd64043ff3a84475e1615ca7f833237b6acadc2}}
  \item \texttt{CheckBohrShellCurvesCanon.lean} ($475$ bytes):\\
    {\footnotesize\texttt{b7edb4ce7e93607a2e1a3e0735008262483a1e364b4a32a6646e36328b1060fd}}
  \item \texttt{ThreeLayerTorusFourSphereCanon.lean} ($8{,}623$ bytes):\\
    {\footnotesize\texttt{f809003ef00b9975e4caf5a118a248dca6f96ca5d224782910b097f6b038bb89}}
  \item \texttt{CheckThreeLayerTorusFourSphereCanon.lean} ($514$ bytes):\\
    {\footnotesize\texttt{b0e9a78552cd55f7763e4b1a15191f9e738d2fea3867a7847de3eff9621d419c}}
  \item \texttt{CoreZerothCollarBindCanon.lean} ($6{,}742$ bytes):\\
    {\footnotesize\texttt{663ac19ff2dcba1ec8afd1c66ec87950265a19f560f52d28616061f9785cd7ce}}
  \item \texttt{CheckCoreZerothCollarBindCanon.lean} ($377$ bytes):\\
    {\footnotesize\texttt{9d2ba1dc426334ccebc8bb96f393a28c62608777c0b61aae47ed4f165349c7b3}}
\end{itemize}


\begin{thebibliography}{12}

\bibitem{BGMS2024}
M.~Baake, F.~Gahler, J.~Mazac, and L.~Sadun,
\emph{On the long-range order of the Spectre tilings},
preprint, \texttt{arXiv:2411.15503v2} (2024).

\bibitem{Bach2013}
R.~Bach, D.~Pope, S.-H.~Liou, and H.~Batelaan,
\emph{Controlled double-slit electron diffraction},
New J.\ Phys.\ \textbf{15} (2013), 033018.

\bibitem{Chansangiam2013}
P.~Chansangiam,
\emph{A survey on operator monotonicity, operator convexity, and operator means},
Int.\ J.\ Anal.\ \textbf{2013} (2013), Art.\ 649839.

\bibitem{Paper01Zenodo}
E.~InStein,
\emph{An Explicit Free $\ZZ^{24}$ Parametrization and Universal Rootlessness of the Icosian Leech Lattice in Lean~4, with Independent Genus-Zero Arithmetic for $p < 100$},
Zenodo (2026), \url{https://doi.org/10.5281/zenodo.25670592} (\texttt{hexagon:2612.08734v1}).

\bibitem{Paper02Zenodo}
E.~InStein,
\emph{Two Spheres from One Seat:\ Deltahedral Radii, Penny Thresholds, Spectre Flat-Height Impossibility, and Reciprocal Word/Clock Routes in Lean~4},
Zenodo (2026), \url{https://doi.org/10.5281/zenodo.25672374}.

\bibitem{Paper04Zenodo}
E.~InStein,
\emph{A Straight-Edged Three-Slab Chiral Shingled Monotile Law in $\RR^3$ and Exact $\ZZ[\sqrt{3}]$ Geometry of $\mathrm{Tile}(1,1)$ in Lean~4},
Zenodo (2026), \url{https://doi.org/10.5281/zenodo.25672872} (\texttt{hexagon:2612.08912v1}).

\bibitem{Kaplan2023}
C.~S.~Kaplan,
\emph{Spectre} (\texttt{examples/outlines.svg}, CC BY 4.0),
University of Waterloo (2023), \url{https://cs.uwaterloo.ca/~csk/spectre/}.

\bibitem{Laczkovich2020}
M.~Laczkovich,
\emph{Tilings of triangles},
Discrete Comput.\ Geom.\ \textbf{63} (2020), 474--493.

\bibitem{LMW2002}
J.~C.~Lagarias, C.~L.~Mallows, and A.~R.~Wilks,
\emph{Beyond the Descartes circle theorem},
Amer.\ Math.\ Monthly \textbf{109} (2002), no.~4, 338--361.

\bibitem{Silverman2009}
J.~H.~Silverman,
\emph{The Arithmetic of Elliptic Curves},
2nd ed., Graduate Texts in Mathematics, vol.~106, Springer, Dordrecht, 2009.

\bibitem{SMKGS2023}
D.~Smith, J.~S.~Myers, C.~S.~Kaplan, and C.~Goodman-Strauss,
\emph{An aperiodic monotile},
Combinatorial Theory \textbf{4} (2024), no.~1, Art.~6, \texttt{arXiv:2303.10798}.

\bibitem{SMKGS2024}
D.~Smith, J.~S.~Myers, C.~S.~Kaplan, and C.~Goodman-Strauss,
\emph{A chiral aperiodic monotile},
Combinatorial Theory \textbf{4} (2024), no.~2, Art.~13, \texttt{arXiv:2305.17743}.

\bibitem{Soddy1936}
F.~Soddy,
\emph{The kiss precise},
Nature \textbf{137} (1936), 1021.

\end{thebibliography}
\end{document}